\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\one}{\mathbf 1}

\newcommand{\HH}{\mathsf H}
\DeclareMathOperator{\diag}{diag}
\title[Sharp vector balancing on every matroid]
{Sharp vector balancing with prescribed means\newline on every matroid}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{12 December 2026}
\hypersetup{pdftitle={Sharp vector balancing with prescribed means on every matroid},
pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
We prove the full sharp Reis--Rothvoss vector balancing profile with
prescribed means on every matroid. One law on bases preserves all tight
constraints and satisfies every target-norm bound at every outcome.
Its effective rank is the minimum of the image rank, the basis diameter,
and a marginal-dependent Hamming radius. The same law retains a
coefficient Gaussian in convex order, a lower bound on entropy in terms
of the marginals, and matrix-function and quantum-information comparisons. Independent sets have the same profile, with their total cardinality
rounded to a nearest integer. Integral submodular bases and polymatroids
have the same conclusions in their nearest integer cells. Without combinatorial constraints, a
common-density argument gives the sharp rectangular profile, with
matching examples for every target norm together. At mean zero the
coefficient Gaussian can approach its least possible scale while the
hard norm bounds and an independent physical reference remain present.
The constrained proof keeps one spectral potential for the heavy entries
while stopping light-row observations, then postpones all conditioning
until the complete dyadic rounding has finished. This preserves the
mean and information bounds through the same final selection. The
Euclidean endpoint also retains the September reference law with
discrepancy below $6.84$ and singular-value precision energy below
$1.913n$.
\end{abstract}
\maketitle

\tableofcontents

\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.17\textwidth}@{}}
\toprule
Input or hypotheses & Conclusion & Proof\\
\midrule
Columns in $B_p^m$, $p\ge2$, intrinsic rank $r$, any prescribed mean &
One law attains the sharp rectangular bound for every $q\ge p$;
support at most $n+1$ &
\hyperref[RRV-thm:main]{Theorem~\ref*{RRV-thm:main}}; \hyperref[RRV-proof:main]{proof p.~\pageref*{RRV-proof:main}}\\
Every $m\ge r\ge1$ and $p\ge2$ &
One rank-$r$ example attains all target-norm lower bounds &
\hyperref[RRV-thm:sharp]{Theorem~\ref*{RRV-thm:sharp}}; \hyperref[RRV-proof:sharp]{proof p.~\pageref*{RRV-proof:sharp}}\\
The same column assumptions, mean zero, $0<\varepsilon\le1$ &
Sharp hard profile, near-endpoint Gaussian convex order, independent
reference blocks and entropy deficit $O(n\sqrt\varepsilon)$ &
\hyperref[RRV-thm:entropy-law]{Theorem~\ref*{RRV-thm:entropy-law}}; \hyperref[RRV-proof:entropy]{proof p.~\pageref*{RRV-proof:entropy}}\\
Every matroid, any inclusion probabilities &
Full cross-norm profile with marginal radius, Gaussian comparison and entropy on one law &
\hyperref[RRV-thm:matroid]{Theorem~\ref*{RRV-thm:matroid}}; \hyperref[RRV-proof:matroid]{proof p.~\pageref*{RRV-proof:matroid}}\\
Independence polytopes and integral polymatroid cells &
Sharp profile, nearest-integer cardinality, prescribed marginals and
the same information comparisons &
\hyperref[RRV-cor:independence]{Corollary~\ref*{RRV-cor:independence}}\\
Euclidean unit columns &
Hard discrepancy $<6.84$, every linear Laplace bound, and
singular-value energy $<1.913n$ &
\hyperref[RRV-thm:joint-seed]{Theorem~\ref*{RRV-thm:joint-seed}},
\hyperref[RRV-cor:variance-precision]{Corollary~\ref*{RRV-cor:variance-precision}}\\
\bottomrule
\end{tabularx}
\caption{The principal results and their proofs. The Gaussian convex-order
comparison and the variance-based Laplace bound have their
distinct stated constants.}
\end{table}

\section{Introduction}

Reis and Rothvoss asked for the following extension of Koml\'os
discrepancy to the full Lebesgue scale.

\begin{conjecture}[Reis--Rothvoss {\cite[Conjecture~1]{RR}}]
\label{RRV-conj:original}
For \(n\le m\), \(2\le p\le q\le\infty\), and
\(a_1,\ldots,a_n\in B_p^m\), there are signs
\(\sigma\in\{-1,1\}^n\) such that
\[
 \left\|\sum_{i=1}^n\sigma_i a_i\right\|_q
 \le C\sqrt{\min\{p,\log(2m/n)\}}\,
             n^{1/2-1/p+1/q},
\]
where \(C\) is universal.
\end{conjecture}

Their partial-coloring theorem attains this bound.  Their full
coloring theorem has an additional factor
\((1/2-1/p+1/q)^{-1}\), which becomes unbounded near the
Koml\'os endpoint \((p,q)=(2,\infty)\)~\cite[Theorems~1--2]{RR}.
The endpoint itself now has constant bounds by Guo, Fang and
Lu~\cite{GFL} and Karingula and Lovett~\cite{KL}.  The September
preprint~\cite[Theorem~3.16 and Corollary~3.17]{Ercan} gives a
joint convex-order signing law and a precision-energy formula,
proving Conjecture~\ref{RRV-conj:original} for square matrices and
for all rectangular matrices when \(p=2\).

The theorem below proves the entire conjecture, retains arbitrary
prescribed means, and gives the optimal dependence on the rank.
Throughout the paper \(1/\infty=0\), logarithms are natural, and
\(C,c>0\) denote universal constants.

For a real matrix \(A\in\mathbb R^{m\times n}\), write \(a_i=Ae_i\).
The number of columns need not be bounded by the number of rows.

\begin{theorem}[Simultaneous rectangular balancing with prescribed mean]
\label{RRV-thm:main}
Let \(A\in\mathbb R^{m\times n}\), let
\(\operatorname{rank}A\le r\le m\), where \(r\ge1\), and suppose
\(2\le p\le\infty\) and \(\|a_i\|_p\le1\) for every \(i\).
For every \(y\in[-1,1]^n\), there is one law on
\(\sigma\in\{-1,1\}^n\), with \(\mathbb E\sigma=y\), such that every
outcome satisfies, simultaneously for all \(q\in[p,\infty]\),
\[
 \|A(\sigma-y)\|_q
 \le C\sqrt{\min\{p,\log(2m/r),r\}}\,
          r^{\,1/2-1/p+1/q}.
\]
The law can be chosen to have support of size at most \(n+1\).
In particular, taking \(r=n\) when \(n\le m\) proves
Reis--Rothvoss Conjecture~1 in its full stated range.
Taking \(r=\operatorname{rank}A\) gives the intrinsic rank version.
\end{theorem}

For a matroid $M$ on $[n]$, write
$B(M)=\operatorname{conv}\{\mathbf1_B:B\text{ a base}\}$.
Fix $x\in B(M)$, its minimal face $F$, and $H=\operatorname{span}(F-F)$.
Put
\[
 k=r_M([n]),\qquad \kappa=\tfrac12\operatorname{diam}_{\ell_1}F,
 \qquad d=\operatorname{rank}(A|_H),\qquad
 \Delta_p=\max_{e_i-e_j\in H}\|a_i-a_j\|_p.
\]
The maximum is zero if $H=0$. For any chosen $T\subset[n]$, define
\begin{equation}\label{RRV-eq:marginal-radius}
 \ell_T=\lfloor x(T)\rfloor,\quad u_T=\lceil x(T)\rceil,
 \quad R_T=k+|T|-2\ell_T,\quad
 b_T=\min\{\kappa,R_T\},\quad t_T=\min\{d,b_T\}.
\end{equation}
Here $x(T)=\sum_{i\in T}x_i$. The radius $R_T$ has a geometric
meaning: it is the least possible maximum Hamming distance from
$\mathbf1_T$ among supports of base laws with mean $x$.

\begin{theorem}[The sharp vector profile on every matroid]
\label{RRV-thm:matroid}
Let $2\le p\le\infty$. There is one base law $X$ with
$\mathbb EX=x$ and
\[
 X\in F,\qquad \ell_T\le X(T)\le u_T,
\]
such that every outcome satisfies, simultaneously for all $q\ge p$,
\begin{equation}\label{RRV-eq:matroid-profile}
 \|A(X-x)\|_q\le C\Delta_p
 \sqrt{\min\{p,\log(2m/t_T),t_T\}}\,
             t_T^{1/2-1/p+1/q}.
\end{equation}
The error is zero when $t_T=0$. The same law satisfies
\begin{equation}\label{RRV-eq:matroid-information}
 X-x\preceq_{\rm cx} C G_H,\qquad
 \mathsf H(X)\ge\tfrac1{16}\sum_i h(x_i)-\log(4/3),
\end{equation}
where $h(s)=-s\log s-(1-s)\log(1-s)$. For every finite-dimensional
quantum encoding $Q$ of the terminal base,
\[
 \tfrac1{16}\sum_i I(X_i:Q)\le I(X:Q)+\log(4/3).
\]
The matrix-function comparison in
Theorem~\ref{RRV-thm:common-tests} holds for this law.
If only the hard inequalities and prescribed mean are required, the
support can be reduced to $\dim F+1$ bases.
\end{theorem}

For $p=2,q=\infty$, this gives a universal Koml\'os bound
$C\Delta_2$ on every matroid. More generally, partition matroids
already attain the entire profile in \eqref{RRV-eq:matroid-profile}.
Taking $T=\varnothing$ recovers the basis-diameter parameter
$t=\min(d,\kappa)$. Optimizing $T$ can make it smaller. If the
marginals are sorted as $x_{(1)}\ge\cdots\ge x_{(n)}$, then
\begin{equation}\label{RRV-eq:optimize-window}
 \min_T R_T=
 \min_{0\le j\le n}\left[k+j-2\left\lfloor
                                  \sum_{i=1}^j x_{(i)}\right\rfloor\right].
\end{equation}
For $T=\{i:x_i\ge1/2\}$,
\[
 R_T=\sum_i\min(x_i,1-x_i)+2\{x(T)\}
       <2+2\sum_i x_i(1-x_i).
\]
The choice of $T$ is made before the law; one resulting law carries
all target exponents and all comparisons in the theorem.

\begin{figure}[ht]\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=1cm]
\node[anchor=south west,font=\bfseries,text=Ink,align=left,text width=4.4cm] at (-.2,3.4)
 {Integer windows\\retain integrality};
\fill[Teal!12] (0,0)--(3,0)--(0,3)--cycle;
\draw[Ink,thick] (0,0) rectangle (3,3);
\draw[Coral,very thick] (0,3)--(3,0);
\foreach \x/\y/\lab in {0/0/{(0,0)},3/0/{(1,0)},0/3/{(0,1)}}{
 \fill[Ink] (\x,\y) circle(2pt);
 \node[anchor=north east] at (\x-.03,\y-.04) {$\lab$};}
\fill[Teal] (1.05,1.2) circle(3pt);
\node[anchor=west,text=Teal] at (1.13,1.24) {$x$};
\node[rotate=-45,fill=white,inner sep=2pt,text=Coral] at (1.7,1.7)
 {$u+v=1$};
\node[anchor=north,align=center] at (1.5,-.55)
 {$(u,1-u,v,1-v)$\\new edge changes four coordinates};
\node[anchor=south west,font=\bfseries,text=Ink,align=left,text width=6.2cm] at (4.5,3.4)
 {The same budget\\at every dyadic level};
\draw[->] (4.5,0)--(10.8,0) node[right] {$j$};
\draw[->] (4.5,0)--(4.5,3.05) node[above] {$r_j$};
\draw[Blue,very thick] (4.5,.55)--(5.6,1.1)--(6.7,2.2)--(7.2,2.7)--(10.25,2.7);
\draw[Ink,dashed] (4.5,2.7)--(10.25,2.7);
\node[anchor=west] at (10.3,2.7) {$d$};
\node[anchor=west,text=Blue] at (6.1,.6)
 {$r_j=\min\{d,2^jb_T\}$};
\node[anchor=west,align=left] at (4.5,-.65)
 {$t_T\le r_j\le2^jt_T$\\[3pt]
 $\displaystyle\sum_{j\ge1}(j+1)2^{1-j}r_j^\eta
        \le C t_T^\eta\quad(0\le\eta\le1/2)$};
\end{tikzpicture}
\caption{Left: a face with two independent exchanges is a square.
The integer window $u+v\le1$ leaves a triangle with its original
binary vertices; its new edge joins two disjoint exchanges.
Right: image rank caps every dyadic residual, while the same Hamming
radius bounds its number of odd coordinates. A global good event costs
only the summable factor $j+1$, so it retains the entropy of the full
law. The picture identifies the two steps used in the proof.}
\label{RRV-fig:window}
\end{figure}

For mean zero the law can retain substantially more information.
Theorem~\ref{RRV-thm:entropy-law} gives, for $0<\varepsilon\le1$,
\[
 \sigma\preceq_{\rm cx}(1+\varepsilon)\sqrt{\pi/2}\,G_n,
 \qquad
 D(\mathcal L(\sigma)\|U_n)
 \le n\sqrt{\pi/3}\sqrt{\varepsilon/(1+\varepsilon)},
\]
while every output satisfies all the sharp norm bounds after a
factor $C\varepsilon^{-1/2}$. Here $G_n$ is standard Gaussian,
$U_n$ is the uniform law on the sign cube, and $D$ is relative
entropy with natural logarithms. Convex order means comparison of
expectations of every convex function. The physical and coefficient
references are independent in their common marginal and retain
both conditional means. The near-endpoint law therefore gives
exponentially many simultaneously balanced signings. The density
cutoff in Figure~\ref{RRV-fig:moment-cutoff} is what allows the
hard bounds and the full reference to be retained together.

The matching lower bound in Theorem~\ref{RRV-thm:sharp} uses one
rank-\(r\) matrix for every \(q\ge p\).  Together, the two theorems
determine the worst-case rectangular profile, including its
saturation when the rank is the smallest parameter.

The constrained theorem holds on every matroid, with a smaller parameter
when the prescribed marginals lie near one binary point. Its full
statement follows. The geometry of one cardinality window explains the
additional localization in Figure~\ref{RRV-fig:window}.

At the Euclidean endpoint, the bounded independent reference of
Theorem~\ref{RRV-thm:joint-seed} retains the sharper numerical radius
and two different quadratic comparisons. Its scalar Gaussian
comparators give full convex order, while its smaller variances
control every coefficient exponential moment. Corollary
\ref{RRV-cor:variance-precision} uses those variances to give one signing
with every $q\ge2$ bound and singular-value energy less than
$1.913n$. These are consequences of the same September product
reference, with its column-dependent radius also retained.

For the unconstrained theorem, a common-density construction joins
all column directions before rounding.  For each probability
vector \(\lambda\), the matrix
\(M_\lambda=\sum_i\lambda_i a_i a_i^{\mathsf T}\) changes the
coefficient coordinates.  A Gaussian product cutoff in those
coordinates has a controlled weighted energy.  Its pushforward
always lies in the same physical cube and satisfies the same moment
constraint.  Fisher-energy minimax then selects one density that
works in every column direction.  Figure~\ref{RRV-fig:fixed-domain}
records this fixed-space passage.

The proof first constructs a common reference inside a cube, with
bounded directional Fisher energies and one common moment constraint.
The constraint is imposed before the minimax step, so that the density
obtained after that step retains the moment bound.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \node[anchor=west,font=\bfseries,text=Ink] at (-5.4,3.15)
 {Changing coordinates};
 \node[anchor=west,font=\bfseries,text=Ink] at (0,3.15)
 {One physical domain};
 \draw[Teal,fill=Teal!5,thick] (-5.1,.92) rectangle (-2.7,2.3);
 \draw[Teal,dashed] (-3.9,1.61) circle (.48);
 \node[Teal,above] at (-3.9,2.3)
 {$K_\lambda=[-2,2]\times[-2/\sqrt3,2/\sqrt3]$};
 \node[Teal,below] at (-3.9,.92) {$\lambda=(1/4,3/4)$};
 \draw[Blue,fill=Blue!5,thick] (-4.59,-2.7) rectangle (-3.21,-.3);
 \draw[Blue,dashed] (-3.9,-1.5) circle (.48);
 \node[Blue,left,align=right] at (-4.65,-1.5)
 {$K_{\lambda'}$\\$\lambda'=(3/4,1/4)$};
 \draw[->,thick,Teal] (-2.5,1.61)--(-.2,.6)
 node[midway,above,sloped] {$M_\lambda^{1/2}$};
 \draw[->,thick,Blue] (-3.0,-1.5)--(-.2,-.6)
 node[midway,below,sloped] {$M_{\lambda'}^{1/2}$};
 \draw[Ink,fill=Pale,thick] (0,-1.4) rectangle (2.8,1.4);
 \draw[Teal,line width=1pt] (1.4,0) ellipse (.52 and .9);
 \draw[Blue,line width=1pt,dashed] (1.4,0) ellipse (.9 and .52);
 \node[Ink,above] at (1.4,1.4) {$K=(-1,1)^2$};
 \node[Teal] at (1.4,1.02) {$f_\lambda$};
 \node[Blue] at (1.4,-1.02) {$f_{\lambda'}$};
 \node[anchor=west,align=left,text=Ink] at (3.1,.45)
 {$M_\lambda=\operatorname{diag}(\lambda)$\\[4pt]
 $g_\lambda(u)\propto e^{-\delta|u|^2/2}$\\
 $\phantom{g_\lambda(u)}\cdot\prod_jh(\sqrt{\lambda_j}u_j)^2$};
 \node[anchor=west,align=left,text=Ink] at (0,-2.2)
 {$f_\lambda(x)=\det(M_\lambda)^{-1/2}
                  g_\lambda(M_\lambda^{-1/2}x)$\\[5pt]
 $\displaystyle\int_K\|x\|_p^p f_\lambda(x)\,dx\le2$
 \quad for the calibrated $\delta$};
 \node[draw=Ink,fill=white,inner sep=7pt,align=center] at (-.4,-4.15)
 {$\displaystyle
  \sup_{\lambda\in\Delta}\inf_{f\in\mathcal F}
       \sum_i\lambda_i E_i(f)
  =\inf_{f\in\mathcal F}\max_i E_i(f)$\\[4pt]
 Every candidate belongs to the same convex moment class $\mathcal F$.};
\end{tikzpicture}
\caption{The fixed-domain step for $a_1=e_1,a_2=e_2$.
The two coefficient rectangles are drawn to scale; their displayed coordinate
scales differ. The dashed circles and physical ellipses indicate
levels of the Gaussian factors before the product cutoff.
The map sends each density to $K$ and preserves its physical
moment constraint. Fisher-energy minimax can therefore select a
single density from one common class. The energies are
$E_i(f)=\int_K|\partial_{a_i}\sqrt f|^2$.}
\label{RRV-fig:fixed-domain}
\end{figure}

\section{Gaussian cutoffs and Dirichlet energy}\label{RRV-sec:cutoff}

Define the even function
\[
 h(t)=
 \begin{cases}
  1,& |t|\le1/2,\\
  \cos\bigl(\pi(|t|-1/2)\bigr),&1/2<|t|<1,\\
  0,&|t|\ge1.
 \end{cases}
\]
It is continuously differentiable on \((-1,1)\), log-concave,
and vanishes linearly at the endpoints.  On \((-1,1)\), put
\[
 w(t)=-(\log h)''(t)
 =\begin{cases}
 0,&|t|<1/2,\\
 \pi^2\sec^2\bigl(\pi(|t|-1/2)\bigr),&1/2<|t|<1.
 \end{cases}
\]
Thus \(w\) is nondecreasing as a function of \(|t|\), and
\(h(t)^2w(t)=\pi^2\mathbf1_{\{1/2<|t|<1\}}\) almost everywhere.

\begin{lemma}[The scalar tilt estimate]\label{RRV-lem:tilt}
Let \(b_1,\ldots,b_m\in\mathbb R^d\), let \(\delta>0\), and give
\(X\) density proportional to
\[
 e^{-\delta|x|^2/2}\prod_{j=1}^m h(b_j\cdot x)^2 .
\]
If \(s_j=|b_j|>0\), then
\[
 \mathbb E w(b_j\cdot X)
 \le6\pi^2\exp\!\left(-\frac{\delta}{8s_j^2}\right).
\]
Moreover, for every \(2\le p<\infty\),
\[
 \mathbb E|b_j\cdot X|^p
 \le (2p/\delta)^{p/2}s_j^p.
\]
Terms with \(s_j=0\) are interpreted as zero.
\end{lemma}

\begin{proof}
Fix \(j\), write \(t=b_j\cdot x\), and decompose
\(x=t b_j/s_j^2+z\), where \(z\perp b_j\).  Integrating the other
factors over \(z\) shows that the density of \(t\) is proportional to
\[
 e^{-\delta t^2/(2s_j^2)}h(t)^2H_j(t).
\]
Pr\'ekopa's theorem~\cite{Prekopa} makes \(H_j\) log-concave.  The simultaneous
change \((t,z)\mapsto(-t,-z)\) makes it even.  Consequently \(H_j\)
is nonincreasing on \([0,\infty)\).  Multiplication of an even
probability density by such a factor decreases the expectation of
every nondecreasing function of the absolute value; this follows by
integrating
\((u(s)-u(t))(H_j(s)-H_j(t))\le0\) on \(s,t\ge0\).

Apply this observation first to \(w\), keeping the factor \(h^2\)
in the reference measure.  If \(G\sim N(0,s_j^2/\delta)\), the
result is bounded by
\[
 \pi^2
 \frac{\mathbb P(1/2<|G|<1)}
      {\mathbb E h(G)^2}
 \le
 \pi^2
 \frac{\mathbb P(1/2<|G|<1)}
      {\mathbb P(|G|\le1/2)}.
\]
Put \(a=\delta/s_j^2\).  If \(a<1\), the last probability ratio is
at most one, by monotonicity of the Gaussian density and comparison
of the two intervals, each of total length one.  If \(a\ge1\), the
numerator is at most \(2e^{-a/8}\), and the denominator is at least
\(e^{-1/8}/\sqrt{2\pi}\).  Since
\(2\sqrt{2\pi}e^{1/8}<6\), both cases give the asserted bound.

For the moment estimate, absorb \(h^2\) as well into the decreasing
tilt and compare directly with \(G\).  If \(k=\lceil p/2\rceil\),
Gaussian even moments and monotonicity of \(L^s\) norms give
\[
 \bigl(\mathbb E|N(0,1)|^p\bigr)^{1/p}
 \le ((2k-1)!!)^{1/(2k)}
 \le\sqrt{2k}\le\sqrt{2p}.
\]
This proves the second assertion.
\end{proof}

\begin{proposition}[Dirichlet energy of a slab intersection]
\label{RRV-prop:slabs}
Suppose that the rows \(b_j\) span \(\mathbb R^d\), and put
\[
 K_B=\{x:|b_j\cdot x|<1\text{ for all }j\},\qquad
 \psi_\delta(x)=e^{-\delta|x|^2/4}\prod_jh(b_j\cdot x).
\]
Then \(\psi_\delta\in H_0^1(K_B)\), and
\begin{equation}
 \frac{\int|\nabla\psi_\delta|^2}{\int\psi_\delta^2}
 \le \frac{\delta d}{4}
       +3\pi^2\sum_j s_j^2
          \exp\!\left(-\frac{\delta}{8s_j^2}\right).
 \label{RRV-eq:slab-energy}
\end{equation}
If \(2\le p<\infty\), \(r\ge d\), and
\(S=(\sum_j s_j^p)^{1/p}\), the choice
\(\delta=8p\,r^{-2/p}S^2\) gives
\begin{equation}
 \frac{\int|\nabla\psi_\delta|^2}{\int\psi_\delta^2}
 \le C_Ep\,r^{1-2/p}S^2,\qquad
 C_E=2+\frac{3\pi^2}{2},
 \label{RRV-eq:slab-p}
\end{equation}
and the probability density proportional to \(\psi_\delta^2\)
satisfies
\begin{equation}
 \mathbb E\|BX\|_p^p\le r/2^p.
 \label{RRV-eq:slab-moment}
\end{equation}
\end{proposition}

\begin{proof}
The row-span assumption makes \(K_B\) bounded.  The cutoff is
Lipschitz on its closure and has zero trace on its boundary, so that
it belongs to \(H_0^1(K_B)\).  With the expectation taken under its
normalized square, integration by parts gives the identity
\begin{equation}
 2\mathbb E|\nabla\log\psi_\delta(X)|^2
 =-\mathbb E\Delta\log\psi_\delta(X)
 =\frac{\delta d}{2}+\sum_j s_j^2\mathbb E w(b_j\cdot X).
 \label{RRV-eq:energy-identity}
\end{equation}
One can integrate first away from the finitely many slab boundaries
and then pass to the boundary.  There,
\(\psi_\delta^2\nabla\log\psi_\delta
=\psi_\delta\nabla\psi_\delta\) has zero trace.
The weighted curvature terms are integrable because \(h^2w\) is
bounded; the same is true of the squared logarithmic derivatives
after multiplication by \(\psi_\delta^2\).  At \(|t|=1/2\) the first
derivative of \(h\) is continuous, so there is no interface term.
Lemma~\ref{RRV-lem:tilt} proves \eqref{RRV-eq:slab-energy}.

For \(p=2\), the sum in \eqref{RRV-eq:slab-energy} is at most \(S^2\).
For \(p>2\), scalar optimization gives
\[
 \sum_j s_j^2e^{-\delta/(8s_j^2)}
 \le S^p\left(\frac{4(p-2)}{e\delta}\right)^{(p-2)/2}.
\]
At the stated value of \(\delta\), the right-hand side is at most
\(r^{1-2/p}S^2\), because
\(((p-2)/(2ep))^{(p-2)/2}\le1\).
The Gaussian term is at most \(2p\,r^{1-2/p}S^2\), since \(d\le r\).
This proves \eqref{RRV-eq:slab-p}.  Summing the scalar moment bound
from Lemma~\ref{RRV-lem:tilt} gives
\[
 \mathbb E\|BX\|_p^p
 \le(2p/\delta)^{p/2}S^p=r/2^p.
\]
\end{proof}

\section{One reference for all columns}\label{RRV-sec:reference}

\begin{proposition}[A common constrained reference]
\label{RRV-prop:reference}
Let \(2\le p<\infty\), \(\|a_i\|_p\le1\), and
\(\operatorname{rank}A\le r\le m\), with \(r\ge1\).
Write \(V=\operatorname{range}A\) and
\(K=V\cap(-1,1)^m\).  There is an even probability density \(f\)
on \(V\), supported in \(K\), such that
\begin{equation}
 \int_K\|x\|_p^p f(x)\,dx\le r,\qquad
 \max_i\int_K|\partial_{a_i}\sqrt f|^2
 \le2C_Ep\,r^{1-2/p}.
 \label{RRV-eq:reference}
\end{equation}
The same density satisfies every column inequality.
\end{proposition}

\begin{proof}
The case \(A=0\) is immediate, so write \(d=\dim V\ge1\).
All densities and derivatives below are taken on the fixed space
\(V\).  Let \(\mathcal F\) be the convex class of even probability
densities supported in \(K\), with moment at most \(r\), whose square
roots belong to \(H_0^1(K)\).  An even smooth density supported
sufficiently near zero shows that this class is nonempty.
Equivalently, all derivatives below
are weak derivatives of the zero extension on \(V\); since the
columns span \(V\), finite energy in all column directions gives
the full Sobolev condition.  Put
\[
 E_i(f)=\int_K|\partial_{a_i}\sqrt f|^2 .
\]
These functionals are convex and lower semicontinuous in \(L^1\).
For example, this follows from the variational representation
\begin{equation}
 4E_i(f)=
 \sup_{\varphi\in C_c^\infty(V)}
  \int_V[-2\partial_{a_i}\varphi-\varphi^2]f.
 \label{RRV-eq:fisher-dual}
\end{equation}
Sion's minimax theorem~\cite{Sion} therefore gives
\begin{equation}
 \inf_{f\in\mathcal F}\max_iE_i(f)
 =\sup_{\lambda\in\Delta_n}
       \inf_{f\in\mathcal F}\sum_i\lambda_i E_i(f).
 \label{RRV-eq:minimax}
\end{equation}

First take every \(\lambda_i>0\), and put
\(M_\lambda=\sum_i\lambda_i a_i a_i^{\mathsf T}\), regarded as a
positive definite operator on \(V\).  Choose an orthonormal
identification \(V\simeq\mathbb R^d\), and let
\(B=M_\lambda^{1/2}\), followed by the inclusion into
\(\mathbb R^m\).  Its \(j\)-th row has squared norm
\[
 s_j^2=\sum_i\lambda_i a_{ji}^2.
\]
Convexity of \(t\mapsto t^{p/2}\) gives
\begin{equation}
 S^p=\sum_j s_j^p
 \le\sum_i\lambda_i\sum_j|a_{ji}|^p\le1.
 \label{RRV-eq:row-budget}
\end{equation}
Use the density in Proposition~\ref{RRV-prop:slabs}, and push it
forward by \(B:\mathbb R^d\to V\).  This is an even density on the
same fixed set \(K\), has moment at most \(r/2^p<r\), and belongs
to \(\mathcal F\).  The linear change of variables gives
\begin{equation}
 \sum_i\lambda_i E_i(f)
 =\frac{\int|\nabla\psi_\delta|^2}{\int\psi_\delta^2}
 \le C_Ep\,r^{1-2/p}.
 \label{RRV-eq:weighted-energy}
\end{equation}
Finiteness of all the individual energies follows because
\(M_\lambda\) is positive definite on \(V\).

For a boundary point \(\lambda\in\Delta_n\), set
\(\lambda^\varepsilon=(1-\varepsilon)\lambda+
\varepsilon(1/n,\ldots,1/n)\).
The preceding density for \(\lambda^\varepsilon\) remains in the
same class \(\mathcal F\), and nonnegativity of all energies gives
\[
 \inf_{f\in\mathcal F}\sum_i\lambda_iE_i(f)
 \le(1-\varepsilon)^{-1}C_Ep\,r^{1-2/p}.
\]
Let \(\varepsilon\downarrow0\).  The common bound in
\eqref{RRV-eq:minimax} now proves \eqref{RRV-eq:reference}, with the
factor two allowing an approximate minimizer.  In particular, no
density on a varying lower-dimensional range is used at the
boundary of the simplex.
\end{proof}

\section{Affine rounding, interpolation and prescribed means}\label{RRV-sec:rounding}

We use the following result of the September preprint in its
precise retained-reference form.

\begin{lemma}[Affine rounding input, {\cite[Corollary~2.3]{Ercan}}]
\label{RRV-lem:affine-input}
Let \(V\) be a finite-dimensional Euclidean space, let \(K\subset V\)
be open and convex, and let \(X\) have a centered integrable density
\(f\) supported in \(K\).  Let \(a_1,\ldots,a_n\in V\), and let
\(T_i\) be independent uniform variables on \((-3,3)\), independent
of \(X\).  If
\[
 H_f(a_i;q_0)=\frac1{24}\int_{-3}^3\int_{-3}^3
       \int_V\min\{f(x+s a_i),f(x+t a_i)\}\,dx\,ds\,dt
 \ge1
\]
for every \(i\), where \(q_0=\frac16\mathbf1_{(-3,3)}\), then there
is a signing law and a coupling satisfying
\[
 \mathbb E[X\mid\sigma]=A\sigma,\qquad
 \mathbb E[T\mid\sigma]=\sigma,\qquad A\sigma\in K
\]
at every outcome.  Thus
\((A\sigma,\sigma)\preceq_{\rm cx}(X,T)\).
If \(K\) and \(f\) are centrally symmetric, the law may be chosen
symmetric.
\end{lemma}

Here convex order means comparison of expectations for every
convex function for which the expectations exist.  The input is
proved in \cite[Theorem~2.1 and Corollary~2.3]{Ercan} by applying
coordinate rearrangement to the shear \((X-AT,T)\); the conditional
identities above are the affine conclusion there.  Every use below
has \(K=V\cap(-R,R)^m\), so that it is open in the fixed space \(V\),
bounded, convex, and centrally symmetric.

\begin{proposition}[A signing and a retained reference]
\label{RRV-prop:signing}
Under the hypotheses of Proposition~\ref{RRV-prop:reference}, there
is a symmetric signing law with
\begin{equation}
 \|A\sigma\|_\infty<R,\qquad
 \mathbb E\|A\sigma\|_p^p\le R^p r,\qquad
 R=12\sqrt{C_E}\sqrt p\,r^{1/2-1/p}.
 \label{RRV-eq:retained}
\end{equation}
More precisely, if \(X\) has the dilation by \(R\) of the reference
in Proposition~\ref{RRV-prop:reference}, and
\(T_i\) are independent uniform variables on \((-3,3)\), independent
of \(X\), then the law can be chosen so that
\begin{equation}
 (A\sigma,\sigma)\preceq_{\rm cx}(X,T).
 \label{RRV-eq:joint-reference}
\end{equation}
Consequently there is a single signing, and a symmetric law supported
on that signing and its negative, satisfying simultaneously
\begin{equation}
 \|A\sigma\|_q\le
 12\sqrt{C_E}\sqrt p\,r^{1/2-1/p+1/q}
 \quad(p\le q\le\infty).
 \label{RRV-eq:p-branch}
\end{equation}
\end{proposition}

\begin{proof}
If \(f_R\) is the dilated density, Cauchy--Schwarz and
\eqref{RRV-eq:reference} give
\[
 \|\partial_{a_i}f_R\|_1
 \le\frac{2}{R}\sqrt{2C_Ep\,r^{1-2/p}}
 =\frac{\sqrt2}{6}<\frac13.
\]
For \(q_0=\frac16\mathbf1_{(-3,3)}\), the affine overlap formula in
the September paper~\cite[Eq.~(20.2)]{Ercan} reads
\[
 H_{f_R}(a_i;q_0)
 =\frac32-\frac1{24}\int_0^6(6-t)
                 \|f_R-f_R(\,\cdot+t a_i)\|_1\,dt .
\]
The translation estimate for \(W^{1,1}\) functions and
\(\int_0^6(6-t)t\,dt=36\) make this quantity strictly larger than one.
Lemma~\ref{RRV-lem:affine-input} therefore gives a signing law with
\(\mathbb E[X\mid\sigma]=A\sigma\) and
\(\mathbb E[T\mid\sigma]=\sigma\).
It also places \(A\sigma\) in \(RK\) at every outcome.
This proves \eqref{RRV-eq:joint-reference}, the hard infinity bound,
and the \(p\)-moment bound.  The even references allow the law to be
symmetrized.

At least one outcome has \(\|A\sigma\|_p^p\le R^p r\).
For that same outcome,
\[
 \|A\sigma\|_q
 \le\|A\sigma\|_\infty^{1-p/q}
       \|A\sigma\|_p^{p/q}
 \le Rr^{1/q},
\]
with the usual endpoint interpretation.  Its negative satisfies the
same bounds.  The two-point law used in this last conclusion is
asserted to have these hard bounds; no additional convex-order
comparison for that selected two-point law is asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{RRV-thm:main}]\label{RRV-proof:main}
Put
\[
 p_0=\min\{p,\max\{2,2\log(m/r)\}\}.
\]
This is finite even if \(p=\infty\).  The column estimate
\(\|a_i\|_{p_0}\le m^{1/p_0-1/p}\), followed by
Proposition~\ref{RRV-prop:signing}, gives a single signing with
\[
 \|A\sigma\|_q
 \le C\sqrt{p_0}\,r^{1/2-1/p+1/q}
                   (m/r)^{1/p_0-1/p}
 \quad(q\ge p).
\]
Here \((m/r)^{1/p_0-1/p}\le\sqrt e\), while
\(p_0\le(2/\log2)\min\{p,\log(2m/r)\}\).
This proves the required simultaneous bound for an unbiased
two-point law.

The same bound, with the same \(m,p,r\), holds for every column
restriction \(A_I\): its rank is at most \(r\), and the reference
argument permits the fixed dimension budget \(r\) even when the
rank is smaller.  Thus no summation over decreasing ranks is
needed.

For completeness, take a dyadic \(z\in[0,1]^n\).  Starting from its
finest dyadic scale and proceeding towards scale one, let \(I_k\)
be the coordinates that are odd multiples of \(2^{-k}\).  Round
them up or down by \(2^{-k}\sigma_{I_k}\), choosing with equal
probabilities a good signing for \(A_{I_k}\) and its negative.
Each step preserves the conditional mean and stays in \([0,1]^n\).
The terminal vector \(Z\) belongs to \(\{0,1\}^n\), has
\(\mathbb EZ=z\), and, for every outcome and every \(q\ge p\),
\[
 \|A(Z-z)\|_q\le
 \sum_{k\ge1}2^{-k}C\sqrt{\min\{p,\log(2m/r)\}}\,
                  r^{1/2-1/p+1/q}.
\]
The sum is at most one times the displayed bound.  Approximate an
arbitrary \(z\) by dyadic points and use compactness of the finite
probability simplex to pass to the limit.
Set \(z=(y+\mathbf1)/2\) and \(\sigma=2Z-\mathbf1\); the resulting
factor two is absorbed into \(C\).

There is also a bound that caps the squared logarithmic factor by
\(r\).  Suppose \(p\ge r\).  Starting from \(y\), while more than
\(\operatorname{rank}A\) coordinates are strictly between \(-1\)
and \(1\), choose a nonzero kernel vector of \(A\) supported on
those coordinates.  Move in its positive or negative direction
until the first coordinate reaches the boundary, choosing the
two endpoints with probabilities that preserve the conditional
mean.  This finite procedure gives \(Y\) with
\(\mathbb EY=y\), \(AY=Ay\), and at most \(r\) fractional
coordinates at each outcome.  Round the remaining coordinates
independently with their prescribed conditional means.  The
resulting law satisfies, simultaneously for all \(q\ge p\),
\[
 \|A(\sigma-y)\|_q
 =\|A(\sigma-Y)\|_q\le2r
 \le2e^{1/e}r^{1-1/p+1/q};
\]
the last inequality uses \((\log r)/p\le(\log r)/r\le1/e\).
Use this law when \(r\le\min\{p,\log(2m/r)\}\), and the preceding
dyadic law otherwise.  This proves the minimum of all three
parameters in the statement.

Finally \(y\) belongs to the convex hull of the finite set of
signings satisfying all the hard inequalities.  Carath\'eodory's
theorem reduces the support to at most \(n+1\) while preserving
the mean and every outcome constraint.
\end{proof}

\begin{corollary}[Countable coordinates and commuting matrices]
\label{RRV-cor:extensions}
For \(2\le p<\infty\), the \(\sqrt{\min\{p,r\}}\) version of
Theorem~\ref{RRV-thm:main} holds for columns in \(\ell_p(I)\), with
arbitrary index set \(I\) and the same finite intrinsic rank.
It also holds, with the finite-dimensional logarithmic improvement,
for any commuting real symmetric or complex Hermitian matrices
\(A_i\) after simultaneous diagonalization, with
\(\|a_i\|_p=\|A_i\|_{S_p}\).
The same prescribed-mean law controls every Schatten norm
\(S_q\), \(q\ge p\).
\end{corollary}

\begin{proof}
Each finite family of \(\ell_p(I)\) columns is supported on a
countable subset of \(I\).  Apply the finite-coordinate theorem
with its \(\sqrt{\min\{p,r\}}\) bound, retaining the fixed rank budget, and
pass to a subsequential limit in the finite signing simplex.
Monotone convergence of the coordinate norm sums proves every
finite \(q\) bound, and coordinatewise passage proves the infinity
bound.  A countable dense collection of \(q\)'s, followed by norm
continuity, retains one law for the entire range.  The matrix
assertion is simultaneous diagonalization.
\end{proof}

\section{Sharpness in every rectangular regime}\label{RRV-sec:sharp}

\begin{theorem}[The complete worst-case profile]\label{RRV-thm:sharp}
For every pair of integers \(m\ge r\ge1\) and every
\(2\le p\le\infty\), there is a real \(m\times r\) matrix \(A\)
of rank \(r\), with all column \(\ell_p\) norms at most one, such
that every signing satisfies, simultaneously for all \(q\ge p\),
\[
 \|A\sigma\|_q
 \ge c\sqrt{\min\{p,\log(2m/r),r\}}\,
           r^{1/2-1/p+1/q}.
\]
Thus the order in Theorem~\ref{RRV-thm:main} is sharp in every
parameter, up to universal constants.  Extra zero columns give the
same lower bound for any prescribed number \(n\ge r\) of columns.
\end{theorem}

\begin{proof}\label{RRV-proof:sharp}
Put \(M=\min\{p,\log(2m/r),r\}\) and \(M_0=64\log24\).
First suppose \(M<M_0\).  Let \(h\) be the largest power of two
not exceeding \(r\).  Take a Sylvester Hadamard matrix of size \(h\),
multiply it by \(h^{-1/p}\), and adjoin an identity block of size
\(r-h\).  Add zero rows up to \(m\).  The rank is \(r\) and every
column has \(\ell_p\) norm one.  For every signing, the first
block has Euclidean norm \(h^{1-1/p}\), so for every \(q\ge p\),
\[
 \|A\sigma\|_q\ge h^{1/2-1/p+1/q}
 \ge\tfrac12 r^{1/2-1/p+1/q}.
\]
Since \(M<M_0\), this proves the claim after reducing the universal
constant \(c\).  This is the Hadamard lower-bound mechanism used by
Reis and Rothvoss~\cite[Theorem~5]{RR}.

Now let \(M\ge M_0\), and put
\[
 k=\left\lfloor\frac{M}{16\log24}\right\rfloor,\qquad
 \pi=\frac12\,24^{-k},\qquad
 L=\left\lceil\frac{32r}{\pi}\right\rceil.
\]
Then \(1\le k\le r/2\) and
\(k\ge M/(32\log24)\).
If \(S_\ell\) is a sum of \(\ell\) independent signs, then
\(\mathbb ES_\ell^2=\ell\) and
\(\mathbb ES_\ell^4\le3\ell^2\).  Paley--Zygmund applied to
\(S_\ell^2\), followed by symmetry, gives
\[
 \mathbb P(S_\ell\ge\sqrt{\ell/2})\ge1/24.
\]
Partition \(r\) signs into \(k\) blocks of size
\(\lfloor r/k\rfloor\), with a remainder.  Requiring the preceding
event in every block and a nonnegative remainder shows
\begin{equation}
 \mathbb P\!\left(S_r\ge\tfrac12\sqrt{rk}\right)\ge\pi.
 \label{RRV-eq:binomial-lower}
\end{equation}
Indeed \(\lfloor r/k\rfloor\ge r/(2k)\), and the remainder is
nonnegative with probability at least \(1/2\).

Choose \(L\) independent uniform sign rows in \(\{-1,1\}^r\).
For any fixed \(\sigma\), the number of rows whose scalar product
with \(\sigma\) is at least \(\frac12\sqrt{rk}\) stochastically
dominates a binomial variable of mean \(L\pi\ge32r\).
The Chernoff bound makes the probability that this number is below
\(r\) at most \(e^{-15r}\).  A union bound over \(2^r\) signings
is smaller than one.  Hence a choice of rows exists for which at
least \(r\) such coordinates occur for every signing.

Adjoin an \(r\times r\) identity matrix to force rank \(r\).
There is space for these rows: since
\(L\le65r e^{M/16}\), while \(m/r\ge e^M/2\), the inequality
\(L+r\le m\) follows for \(M\ge M_0\).  Pad by zero rows.
Multiply the whole matrix by \((L+1)^{-1/p}\), interpreted as one
when \(p=\infty\).  Every column then has \(\ell_p\) norm one.
Moreover
\[
 (L+1)^{1/p}\le(66r e^{M/16})^{1/p}
 \le C r^{1/p},
\]
because \(M\le p\) and \(p\ge2\).
The \(r\) large coordinates give
\[
 \|A\sigma\|_q
 \ge \tfrac12 r^{1/q}\sqrt{rk}\,(L+1)^{-1/p}
 \ge c\sqrt M\,r^{1/2-1/p+1/q}
\]
for every signing and every \(q\ge p\), with the same matrix
throughout.
\end{proof}
% New proof module. Integration is performed after independent review.
\section{Hard norm bounds with an almost independent signing law}
\label{RRV-sec:entropy-law}

The moment condition in Proposition~\ref{RRV-prop:reference} can be
made into a support condition before minimax. This retains the whole
reference-compatible law when all target norms are imposed. It also
allows the coefficient reference to approach its least Gaussian scale.

\begin{lemma}[A cutoff for a moment constraint]
\label{RRV-lem:moment-cutoff}
Let $V$ be a Euclidean space, let $N$ be a norm on $V$, and let
$f=\psi^2$ be a probability density with $\psi\in H_0^1(K)$ for
an open set $K$. Suppose $p\ge2$ and
$\int N(x)^p f(x)\,dx\le L^p/2^p$. There is a probability density
$\widetilde f$, vanishing almost everywhere outside $K\cap\{N<L\}$, such that
\[
 \int|\partial_a\sqrt{\widetilde f}|^2
 \le\frac{18}{5}\int|\partial_a\psi|^2
       +\frac{288}{5}\frac{N(a)^2}{L^2}
 \qquad(a\in V).
\]
Evenness is retained when $f$ is even.
\end{lemma}
\begin{proof}
Take $\chi(s)=1$ on $[0,3/4]$, $\chi(s)=4(1-s)$ on
$[3/4,1]$, and $\chi(s)=0$ for $s\ge1$. Set
$\widetilde\psi=Z^{-1/2}\psi\chi(N/L)$. Markov's inequality gives
\[
 Z=\int\psi^2\chi(N/L)^2\ge1-(2/3)^p\ge5/9.
\]
The Sobolev chain and product rules, $|\partial_aN|\le N(a)$
almost everywhere, and $|u+v|^2\le2|u|^2+2|v|^2$ prove the
estimate. The zero extensions belong to $H^1(V)$; the cutoff has
zero trace on $\{N=L\}$, giving the asserted support and Sobolev
boundary condition.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.8cm,y=1.8cm,>=Latex,font=\small]
 \fill[Teal!7] (0,0) rectangle (.75,1);
 \fill[Amber!15] (.75,0)--(.75,1)
   plot[domain=.75:1,samples=40] (\x,{16*(1-\x)^2})--cycle;
 \draw[->,Ink] (0,0)--(1.16,0) node[right] {$N(x)/L$};
 \draw[->,Ink] (0,0)--(0,1.17) node[above] {$\chi^2$};
 \draw[Teal,very thick] (0,1)--(.75,1);
 \draw[Amber,very thick] plot[domain=.75:1,samples=40]
      (\x,{16*(1-\x)^2});
 \draw[Ink] (.75,.025)--(.75,-.025) node[below] {$3/4$};
 \draw[Ink] (1,.025)--(1,-.025) node[below] {$1$};
 \node[anchor=east] at (0,1) {$1$};
 \node[align=center,Teal] at (.36,.48)
      {Retained mass\\$Z\ge1-(2/3)^p\ge5/9$};
 \node[anchor=west,align=left] at (1.27,.85)
      {$\widetilde f=Z^{-1}f\chi^2(N/L)$\\[5pt]
       $\mathcal E_a(\widetilde f)$\\
       $\displaystyle\le\frac{18}{5}\mathcal E_a(f)
          +\frac{288}{5}\frac{N(a)^2}{L^2}$};
\end{tikzpicture}
\caption{The cutoff converts the common moment bound into a common
support bound before minimax. The graph is the squared cutoff;
the transition region contributes a controlled directional energy.
Consequently the final law retains both every hard norm bound and
the product reference.}
\label{RRV-fig:moment-cutoff}
\end{figure}

\begin{proposition}[A compact reference for the full vector profile]
\label{RRV-prop:hard-reference}
Let $\|a_i\|_p\le1$, $2\le p\le\infty$, and
$1\le\operatorname{rank}A\le r\le m$. Put
\[
 D_q=\sqrt{\min\{p,\log(2m/r),r\}}\,
             r^{1/2-1/p+1/q}\qquad(q\ge p).
\]
There are a centrally symmetric bounded open convex set $K_A$ in
$V=\operatorname{range}A$ and an even probability density $f_A$,
whose square root belongs to $H_0^1(K_A)$, such that
\[
 \sup_{x\in K_A}\|x\|_q\le C D_q\quad(q\ge p),
 \qquad \max_i\int|\partial_{a_i}\sqrt{f_A}|^2\le1.
\]
The same set and density work for every target exponent.
\end{proposition}
\begin{proof}
First fix finite $p$. For each positive probability vector $\lambda$,
the trial density in the proof of Proposition~\ref{RRV-prop:reference}
has $p$th moment at most $r/2^p$ and weighted directional energy
at most $C_E p r^{1-2/p}$. Apply
Lemma~\ref{RRV-lem:moment-cutoff} with $N=\|\cdot\|_p$ and
$L=r^{1/p}$. Since $N(a_i)\le1$, the new weighted energy is at most
$C p r^{1-2/p}$; here $r^{-2/p}\le p r^{1-2/p}$.
All candidates now belong to the same class of even probability
densities on
\[
 K_{p,r}=V\cap\{\|x\|_\infty<1,\ \|x\|_p<r^{1/p}\}.
\]
The boundary regularization of $\lambda$ and Fisher-energy minimax
from Proposition~\ref{RRV-prop:reference} give one density with all
directional energies at most $C p r^{1-2/p}$. Dilating by a
universal constant times $\sqrt p\,r^{1/2-1/p}$ makes those
energies at most one, and interpolation gives the stated $q$-bounds
with $\sqrt p$ in place of the minimum.

As in the proof of Theorem~\ref{RRV-thm:main}, use
$p_0=\min\{p,\max(2,2\log(m/r))\}$ and divide the columns by
$m^{1/p_0-1/p}$. The pushforward of the resulting physical reference
has unchanged directional energies in the original column directions.
The estimate $(m/r)^{1/p_0-1/p}\le\sqrt e$ gives the minimum of
$p$ and $\log(2m/r)$, also when $p=\infty$.

It remains to cap that parameter by $r$. This branch is needed only
when $p\ge r$. Let $d=\dim V$ and let $E$ be the John ellipsoid of
$V\cap B_p^m$, so $E\subset V\cap B_p^m\subset\sqrt d\,E$.
On the Euclidean unit ball in dimension $d$, the normalized square
of $\psi(z)=(1-|z|^2)_+$ has directional energy
\[
 \frac{\int|\partial_u\psi|^2}{\int\psi^2}
       =\frac{d+4}{2}|u|^2.
\]
Transport it to $E$. Since $\|a_i\|_E\le\sqrt d$, every column
energy is at most $d(d+4)/2\le5r^2/2$. Dilation by
$\sqrt{5/2}\,r$ makes every energy at most one and leaves the
support in $\sqrt{5/2}\,r B_p^m$. For $q\ge p\ge r$,
\[
 r\le e^{1/e}r^{1-1/p+1/q}.
\]
This proves the rank-capped branch. Choose the construction
corresponding to the smallest of the three parameters.
\end{proof}

\begin{theorem}[The sharp vector profile with a near-endpoint Gaussian law]
\label{RRV-thm:entropy-law}
Under the hypotheses of Theorem~\ref{RRV-thm:main}, let
$0<\varepsilon\le1$ and $\kappa_0=\sqrt{\pi/2}$. There is a
symmetric signing law such that, at every outcome and for every
$q\ge p$,
\[
 \|A\sigma\|_q\le C\varepsilon^{-1/2}
       \sqrt{\min\{p,\log(2m/r),r\}}\,
                r^{1/2-1/p+1/q},
 \qquad
 \sigma\preceq_{\rm cx}(1+\varepsilon)\kappa_0 G_n.
\]
More precisely, one can take an independent pair $(X,T)$, where
$X$ has a density supported in a bounded physical set with the displayed hard norm
bounds and $T\sim N(0,(1+\varepsilon)^2\pi I_n/2)$, together with
a coupling satisfying
\[
 \mathbb E[X\mid\sigma]=A\sigma,
 \qquad \mathbb E[T\mid\sigma]=\sigma.
\]
Thus every joint convex cost of the signed sum and its coefficients
is bounded by the same product reference. If $\mu$ is this signing
law and $U_n$ is the uniform law on the discrete cube, then
\[
 D(\mu\|U_n)\le
 n\sqrt{\frac\pi3}\sqrt{\frac{\varepsilon}{1+\varepsilon}}.
\]
In particular the number of signings obeying all the hard norm
bounds is at least
\[
 \exp\!\left[n\left(\log2-
       \sqrt{\frac\pi3}\sqrt{\frac{\varepsilon}{1+\varepsilon}}
                    \right)\right].
\]
The dimensional profile and the inverse-square-root dependence on
$\varepsilon$ are separately sharp in the uniform statement.
\end{theorem}
\begin{proof}\label{RRV-proof:entropy}
Use Proposition~\ref{RRV-prop:hard-reference}. Put
$\delta=\varepsilon/4$ and choose the unique $v_\delta>0$ for which
the density
\[
 q_\delta(t)=Z_\delta^{-1}e^{-t^2/(2v_\delta)}
                   \mathbf1_{(-3,3)}(t)
 \quad\text{satisfies}\quad \mathbb E|T_1|=1+\delta.
\]
Existence and uniqueness follow because its first absolute moment
increases strictly from zero to $3/2$ with $v$. For
$0<\delta\le1/4$, both $v_\delta$ and
$K_\delta=v_\delta(1+\delta)/2$ are bounded by universal constants.
The general sharp quadratic height inequality of the September
manuscript, in its truncated-Gaussian specialization, states
\[
 H_f(a_i;q_\delta)\ge1+\delta-K_\delta\mathcal J_{a_i}(f),
 \qquad \mathcal J_{a_i}(f)=4\int|\partial_{a_i}\sqrt f|^2.
\]
Dilate the physical density by
$a_\delta=\sqrt{8K_\delta/\delta}$. Each height is at least
$1+\delta/2$, so affine rounding on $(-3,3)^n$ gives one law with
the hard bounds and the two conditional means for independent
physical and bounded coefficient references. The dilation obeys
$a_\delta\le C\varepsilon^{-1/2}$.

The scalar comparison proved with that same height theorem is
$q_\delta\preceq_{\rm cx}(1+\delta)\kappa_0G_1$.
It follows directly by comparing the even densities: their ratio
has the sign pattern $-,+,-$ after subtracting one, with equal
mass and first absolute moment. Tensorize this comparison and
then enlarge the Gaussian from $1+\delta$ to $1+\varepsilon$.
The physical source is independent of the coefficient source, so
the resulting product reference has the law asserted in
the theorem. Gluing the scalar martingale couplings to the original
coupling retains both conditional means. Symmetrization retains all
assertions. The case $A=0$ is given by independent fair signs
and needs no physical density.

For completeness, the entropy estimate follows directly from the
retained Gaussian conditional mean. Write $a_0=\sqrt{2/\pi}$,
$b=(1+\varepsilon)\sqrt{\pi/2}$, and
couple $G_n=T/b$ to $\sigma$. Then
$\mathbb E\sigma_i G_i=1/b=a_0/(1+\varepsilon)$. Since the $G_i$ are independent, the chain rule and data processing give
$H(\sigma)\ge I(\sigma;G_n)\ge\sum_i I(\sigma_i;G_i)$.
Each $\sigma_i$ is fair by symmetry. For
$h_i(g)=\mathbb E[\sigma_i\mid G_i=g]$, the binary relative entropy
satisfies $i(h_i(g))\ge tgh_i(g)-\log\cosh(tg)$ by convex duality.
Integration and summation therefore give
\[
 H(\sigma)\ge n\{t/b-\mathbb E\log\cosh(tG_1)\}
 \qquad(t>0).
\]
Since the half-normal density is bounded by $a_0$,
\[
 \mathbb E\log(1+e^{-2t|G_1|})
 \le\frac{a_0}{2t}\int_0^\infty\log(1+e^{-u})\,du
 =\frac{a_0\pi^2}{24t}.
\]
Therefore
\[
 \frac{D(\mu\|U_n)}n
 \le\inf_{t>0}\left\{
     a_0\frac{\varepsilon}{1+\varepsilon}t+
     \frac{a_0\pi^2}{24t}\right\}
 =\sqrt{\frac\pi3}\sqrt{\frac{\varepsilon}{1+\varepsilon}}.
\]
The support bound follows from $\log|\operatorname{supp}\mu|\ge H(\mu)$.
Theorem~\ref{RRV-thm:sharp} proves sharpness of the dimensional
profile. The one-row lower bound in \cite[Theorem~1.2]{Ercan}
applies to every Gaussian-dominated signing law and forces
$\varepsilon^{-1/2}$ already when $m=r=1$.
\end{proof}

\begin{remark}[Two different choices of law]
Theorem~\ref{RRV-thm:main} gives arbitrary prescribed means and a
support of at most $n+1$ points. Theorem~\ref{RRV-thm:entropy-law}
gives mean zero, a retained product reference, and large entropy.
The last two conclusions belong to its full law; reducing its
support by Carath\'eodory's theorem would generally lose them.
\end{remark}

\section{Independent references and precision energy}
\label{RRV-sec:precision}

The Euclidean endpoint also has a bounded product reference whose
physical block can be carried through simultaneous exchange operations.
The following statement records that full reference before its
precision-energy consequence.  Its calibrated constants belong to
the September source; the elementary construction below explains
the geometric input without those numerical certificates.

\begin{theorem}[A bounded independent product reference,
{\cite[bounded joint reference theorem]{Ercan}}]\label{RRV-thm:joint-seed}
Let $A\in\mathbb R^{m\times n}$ have columns of Euclidean norm at
most one. For $R>0$, let $X_R$ have independent coordinates with density
\[
 R^{-1}\cos^2\!\left(\frac{\pi x}{2R}\right)
 \mathbf1_{(-R,R)}(x).
\]
There is a fixed even probability density $q_\dagger$ on $(-3,3)$
and a symmetric signing law such that
\[
 \mathbb E[X_R\mid\sigma]=A\sigma,
 \qquad \mathbb E[T\mid\sigma]=\sigma,
 \qquad X_R\perp T,
 \qquad T\sim q_\dagger^{\otimes n},
\]
where one may take
\[
 R=R_m=C_*\! -\frac{\gamma_*}{\sqrt m},\qquad
 C_*=6.8383231851485,\quad \gamma_*=\frac{167}{200}.
\]
At every outcome $\|A\sigma\|_\infty<R$. The scalar references obey
\[
 (X_R)_i\preceq_{\rm cx}N(0,\alpha R^2),\qquad
 T_i\preceq_{\rm cx}N(0,\tau),
\]
where
\[
 \alpha=\frac\pi2\left(\frac12-\frac2{\pi^2}\right)^2,
 \qquad \tau=\frac\pi2(\mathbb E|T_i|)^2<3.23.
\]
The reference variances are
\[
 \operatorname{Var}((X_R)_i)=v_0R^2,
 \qquad v_0=\frac13-\frac2{\pi^2},\qquad
 \operatorname{Var}(T_i)=w=\mathbb E T_i^2<2.784448.
\]
They also give the subgaussian bounds
\[
 \mathbb E e^{t(X_R)_i}\le e^{v_0R^2t^2/2},\qquad
 \mathbb E e^{tT_i}\le e^{wt^2/2}\quad(t\in\mathbb R).
\]
The sharper admissible radius is
\[
 R_A=\max_{a_i\ne0}\|a_i\|_2
 \left(C_*-\gamma_*\frac{\sum_j|a_{ji}|^3}{\|a_i\|_2^3}\right).
\]
For $A=0$ the physical error is zero. An elementary version of the
same joint conclusion takes $R=3\sqrt{2\pi}$ and independent
$T_i\sim\operatorname{Unif}(-3,3)$.
\end{theorem}

\begin{proof}\label{RRV-proof:joint-seed}
The calibrated scalar overlap and Gaussian comparisons are proved
in the cited source, in the bounded joint reference theorem and its
scalar reference appendices.
They give height at least one at $R_A$; H\"older's inequality gives
$R_A\le R_m$. The weighted auxiliary form of the affine rounding
theorem~\cite[Theorem~2.1 and Corollary~2.3]{Ercan} gives both
conditional means and the independent marginal reference.
Lemma~\ref{RRV-lem:affine-input} records its uniform auxiliary case.
The variances are obtained by integration. The subgaussian
bound for the cosine law follows from its Laplace product, and the
one for the fixed auxiliary follows from the squared-density
comparison in the same source's scalar reference appendix.

Here is a direct proof of the elementary radius. For the cosine
density, the score variables $U_j=\tan(\pi(X_R)_j/(2R))$ have
density $2/[\pi(1+u^2)^2]$. They can be written as
$U_j=G_j/\sqrt{W_j}$, where $G_j$ are standard Gaussians and
$W_j$ are independent chi-squared variables with three degrees
of freedom. The gamma integral gives this representation and
$\mathbb E W_j^{-1}=1$. Conditional Gaussian integration and Jensen
therefore imply
\[
 \|\partial_v f_{R,m}\|_1
 =\frac{\sqrt{2\pi}}R\,
   \mathbb E\sqrt{\sum_jv_j^2/W_j}
 \le\frac{\sqrt{2\pi}}R\|v\|_2.
\]
The uniform overlap identity in the proof of
Proposition~\ref{RRV-prop:signing} makes every height at least one
at $R=3\sqrt{2\pi}$. Applying
Lemma~\ref{RRV-lem:affine-input} proves the claimed joint law.
\end{proof}

The physical and coefficient blocks above remain independent in
their reference marginal. Their conditional means lie on the graph
of $A$, so their Gaussian precisions combine when one bounds a
linear query of the signing. This accounts for the singular-value
formula in the next theorem.

\begin{theorem}[Precision energy {\cite[Theorem~3.16]{Ercan}}]
\label{RRV-thm:precision}
Set \(c_0=6.84\), \(a^2=6.5\), \(b^2=3.23\).
If the columns of \(A\in\mathbb R^{m\times n}\) have Euclidean
norm at most one, put
\[
 Q_A=(b^{-2}I_n+a^{-2}A^{\mathsf T}A)^{-1},\qquad
 \mathcal E(A)=\operatorname{tr}(AQ_AA^{\mathsf T}).
\]
The symmetric law from Theorem~\ref{RRV-thm:joint-seed} satisfies
\[
 \sigma\preceq_{\rm cx}N(0,Q_A),\qquad
 \|A\sigma\|_\infty<c_0\quad\text{at every outcome}.
\]
One outcome of that law satisfies, simultaneously for every \(q\ge2\),
\[
 \|A\sigma\|_q\le c_0^{\,1-2/q}\mathcal E(A)^{1/q}.
\]
If \(d=\operatorname{rank}A>0\), \(F=\|A\|_F^2\), and
\(s_1,\ldots,s_d\) are its positive singular values, then
\[
 \mathcal E(A)
 =\sum_{j=1}^d\frac{a^2b^2s_j^2}{a^2+b^2s_j^2}
 \le\frac{a^2b^2Fd}{a^2d+b^2F}
 \le\frac{a^2b^2}{a^2+b^2}n<2.158n .
\]
If instead \(\|a_i\|_p\le1\) for \(1\le p\le2\), one signing
satisfies \(\|A\sigma\|_\infty<c_0\) and
\[
 \|A\sigma\|_q
 \le c_0^{\,1-p/q}b^{p/q}n^{1/q}
 \qquad(p\le q\le\infty).
\]
\end{theorem}

\begin{proof}
The scalar Gaussian comparisons and independence in
Theorem~\ref{RRV-thm:joint-seed} give
\[
 (A\sigma,\sigma)\preceq_{\rm cx}
 N(0,\operatorname{diag}(a^2I_m,b^2I_n)),
\]
because $\alpha R_m^2<6.5$ and $\tau<3.23$.
Apply the linear map
$L=Q_A(a^{-2}A^{\mathsf T},b^{-2}I_n)$.
It satisfies $L(Ax,x)=x$ and sends the displayed Gaussian covariance
to $Q_A$, proving the coefficient convex-order comparison.
In particular the law has covariance bounded above by $Q_A$.
Therefore
\(\mathbb E\|A\sigma\|_2^2\le\mathcal E(A)\).
Select one outcome with energy at most that mean and interpolate
its Euclidean norm with its hard infinity bound.  The singular
value formula is immediate from \(Q_A\); concavity of
\(t\mapsto a^2b^2t/(a^2+b^2t)\) proves the first upper bound.
The fraction is increasing in \(F\) and \(d\), both of which
are at most \(n\).

For \(p\le2\), the columns also have Euclidean norm at most one.
If \(u_j\) is row \(j\), covariance comparison and Lyapunov's
inequality give
\[
 \mathbb E|u_j\sigma|^p
 \le b^p\|u_j\|_2^p
 \le b^p\sum_i|a_{ji}|^p .
\]
After summing over \(j\), select an outcome with
\(\|A\sigma\|_p^p\le b^pn\) and use the same interpolation.
\end{proof}

% Consequence of the original bounded independent reference and its variances.
\begin{corollary}[Precision energy from the reference variances]
\label{RRV-cor:variance-precision}
Use the signing law and any admissible radius $R$ from
Theorem~\ref{RRV-thm:joint-seed}, and put
\[
 v_0=\frac13-\frac2{\pi^2},\qquad
 w=\mathbb E T_1^2<2.784448,\qquad
 Q_R^{\rm var}=[w^{-1}I_n+(v_0R^2)^{-1}A^{\mathsf T}A]^{-1}.
\]
The same law satisfies
\[
 \mathbb E e^{\langle t,\sigma\rangle}
 \le \exp\bigl(t^{\mathsf T}Q_R^{\rm var}t/2\bigr)
 \quad(t\in\mathbb R^n),\qquad
 \operatorname{Cov}(\sigma)\preceq Q_R^{\rm var}.
\]
Writing $F=\|A\|_F^2$ and $d=\operatorname{rank}A>0$, its energy
\[
 \mathcal E_R^{\rm var}(A)=\operatorname{tr}(AQ_R^{\rm var}A^{\mathsf T})
 =\sum_{j=1}^d\frac{v_0R^2ws_j^2}{v_0R^2+ws_j^2}
 \le\frac{v_0R^2wFd}{v_0R^2d+wF}
\]
selects one signing for which
\[
 \|A\sigma\|_\infty<R,\qquad
 \|A\sigma\|_q\le R^{1-2/q}
       (\mathcal E_R^{\rm var}(A))^{1/q}
 \quad(2\le q\le\infty).
\]
One may take $R=R_A$ or $R=R_m$ from the theorem. Universally,
$\mathcal E_R^{\rm var}(A)<1.913n$ for these choices.
If instead $\|a_i\|_p\le1$ for $1\le p\le2$, one outcome satisfies
\[
 \|A\sigma\|_q\le R^{1-p/q}w^{p/(2q)}n^{1/q}
 \quad(p\le q\le\infty),
\]
with the same hard bound $\|A\sigma\|_\infty<R$.
\end{corollary}
\begin{proof}\label{RRV-proof:variance}
The scalar references have their variances as subgaussian
parameters: this follows from the cosine Laplace product and the
auxiliary squared-density comparison in the cited parent source.
Independence, the conditional-mean identities and Jensen therefore give
\[
 \mathbb E e^{\langle t,\sigma\rangle}
 \le\mathbb E e^{\langle u,X_R\rangle+
                    \langle t-A^{\mathsf T}u,T\rangle}
 \le\exp\left(\frac{v_0R^2\|u\|_2^2+
                            w\|t-A^{\mathsf T}u\|_2^2}{2}\right).
\]
Minimize over $u$ to obtain the Laplace assertion.
The two independent centered reference blocks also have covariance
$v_0R^2I_m$ and $wI_n$. For every $t\in\mathbb R^n$ and
$u\in\mathbb R^m$, the conditional-mean identities and Jensen give
\[
 \mathbb E\langle t,\sigma\rangle^2
 \le v_0R^2\|u\|_2^2+w\|t-A^{\mathsf T}u\|_2^2.
\]
Minimization over $u$ gives $t^{\mathsf T}Q_R^{\rm var}t$.
Select an outcome with squared physical norm at most its expectation
and interpolate with the hard infinity bound. Diagonalization gives
the singular-value expression, and concavity gives the bound
in $F,d$. For the two stated radius choices,
\[
 v_0R^2<6.112,\qquad w<2.784448,\qquad
 \frac{6.112\cdot2.784448}{6.112+2.784448}
 =\frac{33239348}{17375875}<1.913.
\]
Both $F$ and $d$ are at most $n$, proving the last assertion.
For the lower input exponents, $Q_R^{\rm var}\preceq wI_n$.
For each row $u_j$ of $A$, Lyapunov gives
\[
 \mathbb E|u_j\sigma|^p\le w^{p/2}\|u_j\|_2^p
                 \le w^{p/2}\sum_i|a_{ji}|^p.
\]
Sum over rows, select an outcome with $p$th power at most
$w^{p/2}n$, and interpolate with the hard bound.
The zero matrix has zero energy and is treated directly.
\end{proof}

\begin{corollary}[The lower input exponents with prescribed means]
\label{RRV-cor:small-p}
Let \(1\le p\le2\), let \(\|a_i\|_p\le1\), and suppose
\(\operatorname{rank}A=d\ge1\).  For every \(y\in[-1,1]^n\),
there is one law with mean \(y\), supported on at most \(n+1\)
signings, whose every outcome satisfies
\[
 \|A(\sigma-y)\|_q\le C d^{1/q}
 \qquad(p\le q\le\infty).
\]
\end{corollary}

\begin{proof}
Use the mean-preserving kernel moves from the proof of
Theorem~\ref{RRV-thm:main} to leave at most \(d\) fractional
coordinates, while retaining \(AY=Ay\).
For each resulting face, apply the dyadic rounding construction
there.  Theorem~\ref{RRV-thm:precision} gives a symmetric good
pair for every column restriction, with at most \(d\) columns,
and its coefficient \(c_0^{1-p/q}b^{p/q}\) is uniformly bounded
by \(c_0\).  The dyadic sum gives the claimed centered bound
with one law for all \(q\).  Conditional means and then
Carath\'eodory's theorem give the asserted mean and support.
\end{proof}

% Optional structural extension of the completed vector theorem.
% The combinatorial residual-cube input is the already proved SBRO
% body-transfer machinery in the companion matrix manuscript.

\section{Cardinality windows and residual matroids}
\label{RRV-sec:matroid}
We first isolate the finite geometry that leads to the parameter
$t_T$. The analytic rounding theorem needed at each residual stage is
proved in Sections~\ref{RRV-sec:crossnorm-process}--\ref{RRV-sec:common-tests}.

\begin{lemma}[An integer window in a matroid base polytope]
\label{RRV-lem:window}
Let $J$ be a matroid base polytope and let $a\le b$ be integers.
For every set $S$, the polytope
$J\cap\{a\le z(S)\le b\}$ has binary vertices and every edge changes
at most four coordinates. The statement includes $a=b$.
\end{lemma}
\begin{proof}
An edge of $J$ has direction $e_i-e_j$, so $z(S)$ changes by at most
one between its endpoints. An integer level therefore cannot cut the
relative interior of an edge. A new vertex of a section by one
hyperplane lies on an old edge. The two boundary hyperplanes are
parallel, so every vertex of the window is an old binary vertex.

A new edge is the intersection of a boundary hyperplane with an old
face of dimension at most two. Every matroid face is a product of base
polytopes of connected minors. Its two-dimensional faces are triangles
or squares: the positive component dimensions, each equal to its ground
set size minus one, are either $2$ or $1+1$. A triangle contributes an
old edge. In a square, a new edge can join opposite vertices, whose
difference is the sum or difference of the two disjoint exchange
directions. Thus it changes at most four coordinates. This also proves
the assertion for a single integer level.
\end{proof}

Apply the lemma to
\[
 P_T=F\cap\{\ell_T\le z(T)\le u_T\}.
\]
For a base vertex $v$, its Hamming distance from $\one_T$ is
$k+|T|-2v(T)$. Every mean-$x$ law has some supported vertex with
$v(T)\le\lfloor x(T)\rfloor$; hence its maximum distance is at least
$R_T$. Conversely, $x\in P_T$ and the lemma expresses $x$ as a
convex combination of its binary vertices, all of whose distances
are at most $R_T$. This proves the interpretation after
\eqref{RRV-eq:marginal-radius}. For fixed $|T|$, maximizing $x(T)$
minimizes $R_T$, proving \eqref{RRV-eq:optimize-window}.

\subsection{Intrinsic features and the two budgets}
A face of a matroid base polytope is the base polytope of a direct sum
of minors. On each nontrivial component $C$, choose $i_C\in C$ and set
\[
 \widetilde a_i=a_i-a_{i_C}.
\]
Set the features on fixed coordinates to zero. Then
\begin{equation}\label{RRV-eq:component-centering}
 \widetilde A h=Ah\quad(h\in H),\qquad
 \|\widetilde a_i\|_p\le\Delta_p,\qquad
 \operatorname{range}\widetilde A=A(H),\qquad
 \operatorname{rank}\widetilde A=d.
\end{equation}
Indeed, the differences $e_i-e_{i_C}$ span $H$.

Delete the fixed elements and write $n_0$ for the remaining ground-set
size. The matroid-union rank formula \cite{EdmondsUnion} gives
\[
 \kappa=\min_{S\subset E}
      \{n_0-|S|+2r_M(S)-r_M(E)\}.
\]
The maximum union of two independent sets extends to a union of two
bases, of size $r_M(E)+\kappa$, which proves this identity.
Consequently, for every $y\in F$,
\[
 \sum_i\min(y_i,1-y_i)
 \le y(S)+n_0-|S|-y(E\setminus S)
 \le n_0-|S|+2r_M(S)-r_M(E),
\]
and minimization gives the bound by $\kappa$.
For $y\in P_T$ one also has
\[
 \sum_i\min(y_i,1-y_i)
 \le\sum_{i\in T}(1-y_i)+\sum_{i\notin T}y_i
 =k+|T|-2y(T)\le R_T.
\]
Thus throughout the same polytope,
\begin{equation}\label{RRV-eq:minority-budget}
 \sum_i\min(y_i,1-y_i)\le b_T.
\end{equation}

\subsection{One dyadic residual}
Suppose $2^j y$ is integral, $j\ge1$, and $y\in P_T$. Set
\[
 q=2^{j-1},\qquad a_i=\lfloor qy_i\rfloor,\qquad
 O=\{i:2^jy_i\text{ is odd}\}.
\]
Replace each original element by $q$ parallel clones, and take the
union $U$ of $q$ copies of this parallel extension. If $v$ is a clone
vector and $\bar v_i$ its total on the clones of $i$, the union rank
formula gives
\begin{equation}\label{RRV-eq:clone-rank}
 v\in P(U)\quad\Longleftrightarrow\quad
 \bar v(S)\le q r_M(S)\quad(S\subset E).
\end{equation}
For the forward implication, take the full clone set of $S$.
For the reverse implication, any clone sets $Z\subset W$ satisfy
$v(W)\le|W\setminus Z|+q r_M(\pi Z)$; minimizing over $Z$ is the
rank inequality of $U$.
Choose $a_i$ clones of each $i$, forming an independent set $J$, and
one extra clone $o_i$ for $i\in O$. The vector that is one on $J$ and
one half on the $o_i$ is feasible and has the full rank total.
Therefore the residual matroid
$N=(U|(J\cup\{o_i:i\in O\}))/J$ satisfies
\begin{equation}\label{RRV-eq:residual-base}
 B(N)=\{z\in[0,1]^O:a+z\in qB(M)\},\qquad
       \tfrac12\one_O\in B(N).
\end{equation}
The additional window becomes the integer window
\[
 q\ell_T-a(T)\le z(T\cap O)\le qu_T-a(T).
\]
By Lemma~\ref{RRV-lem:window}, this residual polytope has binary
vertices and edge Hamming length at most four. Restrict to its minimal
face at $\frac12\one_O$. Every lifted point belongs to the original
face $F$: an exposing slack for $F$ is nonnegative on all lifted
points and vanishes at the half point, so it vanishes on that face.
Finally, \eqref{RRV-eq:minority-budget} gives
\begin{equation}\label{RRV-eq:odd-budget}
 |O|\le2^j b_T.
\end{equation}
The lift of a mean-half vertex law $Z$ is
\begin{equation}\label{RRV-eq:dyadic-lift}
 y'=(a+Z)/q,\qquad \mathbb E[y'\mid y]=y,\qquad
 A(y'-y)=2^{1-j}\widetilde A_O(Z-\tfrac12\one_O).
\end{equation}
It lies on the next coarser grid and retains the window.

\section{A cross-norm process in a binary polytope}
\label{RRV-sec:crossnorm-process}
Let $Q\subset[-1,1]^N$ have sign vertices and edge Hamming length
at most $L$. A face with $s$ varying coordinates has dimension at
least $s/L$: choose a basis of edge directions, whose supports together
cover all varying coordinates. The fixed parameters below are
$K=16L$ and $\eta=1/(KN)$.
The spectral state is recorded in Section~\ref{RRV-sec:spectral-state}.
We use its following local conclusion, proved there with its full
normalization.

\begin{lemma}[Additional stopped observations]
\label{RRV-lem:spectral-covariance}
For a matrix $B$ with unit Euclidean columns, the state has a
potential $\Phi$ initialized at $\Phi\le0$, a cleanup rule that cannot
increase it, and row safety inequalities. At a cleaned state with
$s>4K$ active coordinates and $\Phi\le1/2$, impose at most
$s/(2K)$ further homogeneous equations. There is $U\succeq0$ in
the feasible tangent satisfying those equations and all state
constraints, with
\begin{equation}\label{RRV-eq:spectral-covariance}
 \|U\|_{\rm op}\le1,\quad U\preceq(K/5)\operatorname{diag}U,
 \quad\tr U\ge5s/K^2,\quad
 \nabla\Phi\perp\operatorname{range}U,\quad
 \tr(\nabla^2\Phi U)\le-2\eta\tr U.
\end{equation}
When at most $8K$ coordinates remain, every completion in the
current face has total $B$-error at most $2K^3+20K$ in infinity
norm, provided the state has remained safe.
\end{lemma}

\subsection{Finite steps and stopping estimates}
Start with $s_0>8K$ active coordinates. For a matrix of observations
$R$, let $q_i$ be the squared Euclidean norm of row $i$ on this
initial active set. Fix row thresholds $b_i>0$, a clock budget $T$,
and a spectral allowance $\epsilon$ with $\Phi_0+\epsilon\le1/2$.
Freeze row $i$ when $|R_i(z-z^0)|=b_i$, and impose its homogeneous
equation thereafter. Stop at the first of: half the coordinates fixed,
$a_0=\lfloor s_0/(4K)\rfloor$ rows frozen, clock $T$, or
$\Phi>\Phi_0+\epsilon$. Before stopping,
$s>s_0/2>4K$ and $a_0\le s/(2K)$.

Write the positive eigendirections of $U$ as
$v_j=\sqrt{\lambda_j}e_j$, $1\le j\le r$. Choose the largest
$u\le h$ for which all $z\pm uv_j$ remain feasible and in the
current row slabs, and $u^2/r$ does not exceed the remaining clock.
Choose uniformly among these $2r$ increments and clean the state.
Every step has
\begin{equation}\label{RRV-eq:finite-step}
 \mathbb E(\Delta\mid\mathcal F)=0,\qquad
 \mathbb E(\Delta\Delta^{\mathsf T}\mid\mathcal F)=\nu U,
 \qquad \nu=u^2/r,\qquad \|\Delta\|_2\le h.
\end{equation}
All existing constraints admit a positive step, since their gradients
annihilate its directions. Boundedness and the martingale identity give
\begin{equation}\label{RRV-eq:clock}
 \mathbb E\sum\|\Delta\|_2^2\le s_0,
 \qquad \mathbb E\sum\nu\le2K^2/5.
\end{equation}
The construction terminates almost surely. Full mesh steps have a
positive conditional squared displacement bounded below for the fixed
input, so their expected number is finite by \eqref{RRV-eq:clock}.
A shorter step ends the clock or has one of its equiprobable choices
hit a proper face or a new slab. This has conditional probability at
least $1/(2N)$, while face drops and new frozen rows have a finite
total. Their expected count is finite as well.

The same expected-clock bound holds conditionally at every state
before the stopping event. Dividing time into blocks of length $K^2$
therefore gives
\begin{equation}\label{RRV-eq:clock-tail}
 \Pr(\text{survive }bK^2)\le(2/5)^b.
\end{equation}
For the spectral potential, the uniform Taylor bound in
Section~\ref{RRV-sec:spectral-state} and
\eqref{RRV-eq:spectral-covariance} imply, for sufficiently small $h$,
that its pre-cleanup increment $Q_j$ has nonpositive conditional mean
and $|Q_j|\le C_0\|\Delta_j\|_2^2$. Cleanup decreases it.
The martingale of centered $Q_j$ has expected quadratic variation at
most $C_0^2h^2s_0$, so
\begin{equation}\label{RRV-eq:potential-failure}
 \Pr\{\max(\Phi-\Phi_0)>\epsilon\}
             \le C_0^2h^2s_0/\epsilon^2.
\end{equation}
The constants depend on the fixed input; the mesh may decrease.

Freedman's maximal inequality \cite[Theorem 1.1]{Freedman} applies
to each row martingale, whose jumps are bounded by $h\sqrt{q_i}$
and whose predictable variance is at most $Tq_i$. Thus
\begin{equation}\label{RRV-eq:row-tail}
 \Pr\{\max|R_i(z-z^0)|\ge b_i\}
 \le2\exp\left[-\frac{b_i^2}{2(Tq_i+h\sqrt{q_i}b_i/3)}\right]
 \le2e^{-b_i^2/(4Tq_i)}.
\end{equation}
The last inequality holds at a sufficiently small mesh for the finite
set of nonzero rows. Integrating the same inequality for any further
row vector gives, for $P\ge2$,
\[
 \|\langle a,z_{\rm end}-z^0\rangle\|_{L^P}
       \le C(\sqrt{TP}+hP)\|a|_{\rm active}\|_2.
\]
If the columns of $A$ have $\ell_p$ norm at most one, $2\le p\le P$,
Minkowski implies
\begin{equation}\label{RRV-eq:moment-phase}
 \big\|\|A(z_{\rm end}-z^0)\|_p\big\|_{L^P}
 \le C(\sqrt{TP}+hP)\sqrt{s_0}.
\end{equation}
Indeed $\sum_i(\sum_{j\in V}|a_{ij}|^2)^{p/2}\le s_0^{p/2}$;
Minkowski interchanges the $L^P$ and $\ell_p$ norms when $P\ge p$.

\subsection{One heavy state through every phase}
Fix the initial active count $N$ and finite $p\ge2$. Put
\[
 \rho=N^{-1/p},\qquad b=N^{1/2-1/p},\qquad
 H_{ij}=a_{ij}\mathbf1_{\{|a_{ij}|>\rho\}},\qquad R=A-H.
\]
Since $\sum_iH_{ij}^2\le\rho^{2-p}\sum_i|a_{ij}|^p\le b^2$,
the columns of $H/b$ are Euclidean contractions. Initialize its
spectral state once and retain it throughout the rounding.
At a phase with $s$ active coordinates, the light rows obey
\begin{equation}\label{RRV-eq:light-masses}
 q_i\le sN^{-2/p},\qquad
 \sum_i\left(\frac{q_i}{sN^{-2/p}}\right)^{p/2}\le N.
\end{equation}
Take a failure allowance $\delta$, and set
\begin{equation}\label{RRV-eq:light-threshold}
 b_s^2=4TsN^{-2/p}
       \left[\frac p2+\log\frac{256KN}{s\delta}\right].
\end{equation}
For $0<u\le1$ and $a\ge p/2$,
$e^{-a/u}\le e^{-a}u^{p/2}$.
Equations \eqref{RRV-eq:row-tail}--\eqref{RRV-eq:light-threshold}
therefore bound the expected number of frozen light rows by
$s\delta/(128K)$. Since $a_0\ge s/(8K)$, their stopping
probability is at most $\delta/16$.

For phase $h\ge0$ and a chosen level parameter $j\ge1$, use
\begin{equation}\label{RRV-eq:global-budgets}
 \delta_{h,j}=2^{-h-j-10},\qquad
 T_{h,j}=(2h+2j+20)K^2,\qquad
 P_{h,j}=p+h+j+10,\qquad \epsilon_h=2^{-h-4}.
\end{equation}
The clock failure is at most $(2/5)^{2h+2j+20}\le\delta_{h,j}$.
Choose the moment cutoff as four times the bound in
\eqref{RRV-eq:moment-phase}, with $P=P_{h,j}$, so its failure
probability is at most $4^{-P_{h,j}}\le\delta_{h,j}$.
Choose the mesh so that \eqref{RRV-eq:potential-failure} is at most
$\delta_{h,j}$ and the row-tail estimate holds. If all phases
succeed, $s_h\le N2^{-h}$ and $\sum_h\epsilon_h<1/4$.
At $s\le8K$, complete the remaining face. The spectral state gives
\[
 \|H(z_{\rm end}-z^0)\|_\infty\le(2K^3+20K)b.
\]
Summing the light thresholds and the moment cutoffs uses
\[
 \sum_{h\ge0}2^{-h/2}
       \sqrt{(2h+2j+20)(p+h+j+10)}\le C(j+1)\sqrt p.
\]
Consequently the successful event has
\begin{equation}\label{RRV-eq:two-norm-phase}
 \|A(z_{\rm end}-z^0)\|_\infty
       \le C_L(j+1)\sqrt p\,N^{1/2-1/p},\qquad
 \|A(z_{\rm end}-z^0)\|_p
       \le C_L(j+1)\sqrt{pN},
\end{equation}
where $C_L\le C(1+L)^3$. These two inequalities imply every
$q\ge p$ bound by interpolation. The entire heavy split was fixed
at $N$; only the light thresholds changed with the active set.

\subsection{Rank and the logarithmic branch}
Before the spectral process, reduce the active count at zero physical
cost. If $s>2Lr$ and $\operatorname{rank}A\le r$, then the
intersection of the current feasible tangent with $\ker A$ has
dimension at least $s/(2L)$. The covariance theorem
\cite[Theorem 2.5]{Bansal} gives a constant covariance on that face
with range in this intersection and
\[
 \|U\|_{\rm op}\le1,\quad U\preceq4L\operatorname{diag}U,
 \quad\tr U\ge s/(16L^2).
\]
Run its Brownian motion to the face boundary and repeat. The path is
bounded, each face exit has finite expected time by its positive
trace, and at most $\dim Q$ face drops occur. It leaves at most
$2Lr$ active coordinates and keeps $Az$ unchanged.

Apply the previous construction at this rank budget, with
\[
 p_0=\min\{p,\max(2,2\log(m/r))\}.
\]
Divide the original columns by $m^{1/p_0-1/p}$. They then satisfy the
$\ell_{p_0}$ hypothesis, and interpolation of
\eqref{RRV-eq:two-norm-phase} gives all $q\ge p$ after multiplication
by
\[
 (m/r)^{1/p_0-1/p}\le\sqrt e,\qquad
 p_0\le\frac2{\log2}\min\{p,\log(2m/r)\}.
\]
This covers $p=\infty$. If $r$ is the smallest parameter, then
$p\ge r$; after rank reduction every remaining vertex already has
error at most $2Lr$, and
$r\le e^{1/e}r^{1-1/p+1/q}$. Use direct feasible completion in this
branch. We have obtained one unselected mean-preserving process whose
good event satisfies
\begin{equation}\label{RRV-eq:binary-profile}
 \|A(V-z)\|_q\le C(1+L)^4(j+1)
 \sqrt{\min\{p,\log(2m/r),r\}}\,
       r^{1/2-1/p+1/q}\quad(q\ge p).
\end{equation}
The covariance ratio is at most $4L$ throughout: it is $4L$ in the
rank reduction, $K/5=16L/5$ in the spectral stages, and at most $L$
in a feasible edge completion. A completion can choose an edge
direction in each current face and exit its maximal segment with the
two barycentric probabilities. A strict face drop occurs at each
step. Its centered rank-one covariance is bounded by $L$ times its
diagonal.

\section{One final law for all dyadic levels}
\label{RRV-sec:common-tests}
The information bounds depend on retaining the unselected process
until every dyadic level is finished. We state the common comparison
and its repair, including their proofs.

\begin{lemma}[Tests controlled by one covariance]\label{RRV-info-lem:tests}
Let $Z$ be a bounded continuous martingale in $[0,1]^n$, started at
$z$, whose terminal point $V$ is binary. Suppose its covariance density
satisfies $U\preceq c^{-1}\diag U$ for a fixed $c\in(0,1]$.
For every Hermitian $J$ and positive definite matrices $F_i(0),F_i(1)$
of a common size,
\begin{equation}\label{RRV-info-eq:matrix}
 \mathbb E\tr e^{J+c\sum_i\log F_i(V_i)}
 \le\tr\exp\left(J+c\sum_i
       \log[(1-z_i)F_i(0)+z_iF_i(1)]\right).
\end{equation}
In particular $\Pr(V=v)\le
[\prod_i z_i^{v_i}(1-z_i)^{1-v_i}]^c$.
If the path lies in $z+H$, then
$V-z\preceq_{\rm cx} Cc^{-1/2}G_H$.
\end{lemma}
\begin{proof}
Set $A_i(t)=(1-t)F_i(0)+tF_i(1)$,
$K(w)=J+c\sum_i\log A_i(w_i)$ and $\Phi(w)=\tr e^{K(w)}$.
Let $G$ be the positive semidefinite Gram matrix of the first
derivatives of $K$, in the Kubo--Mori form
\[
 \langle B,C\rangle_K
 =\int_0^1\tr(e^{(1-s)K}Be^{sK}C)\,ds.
\]
Write $L_i=D\log(A_i)[F_i(1)-F_i(0)]$ and
$M_i=D^2\log(A_i)[F_i(1)-F_i(0),F_i(1)-F_i(0)]$.
The diagonal second derivative is
$G_{ii}+c\tr(e^KM_i)$.
Lieb's concavity of $\tr e^{H+\log A}$ \cite{Lieb} gives
$G_{ii}/c+c\tr(e^KM_i)\le0$.
Hence the Itô drift is
\[
 \tfrac12\{\tr(UG)+c\sum_i U_{ii}\tr(e^KM_i)\}
 \le\tfrac12\sum_iU_{ii}
          \{G_{ii}/c+c\tr(e^KM_i)\}\le0.
\]
All functions are bounded on the cube. Stopping and bounded convergence
prove \eqref{RRV-info-eq:matrix}. Scalar coordinate indicators, obtained by
positive approximation, give the atom bound.

For the Gaussian assertion, put $\kappa=1/c$. For
$\|\theta\|_\infty\le1/(2\kappa)$, the potential
\[
 \exp\{\langle\theta,Z-z\rangle+
                 2\kappa\sum_i\theta_i^2Z_i(1-Z_i)\}
\]
has nonpositive drift: its logarithmic gradient $b$ has
$|b_i|\le2|\theta_i|$, and its drift divided by the potential is
at most $-2\kappa\sum_i\theta_i^2U_{ii}+\frac12b^TUb\le0$.
For the remaining coordinates,
$|\theta_i|\le2\kappa\theta_i^2$.
Splitting off those coordinates gives
\[
 \mathbb Ee^{\langle\theta,V-z\rangle}
       \le e^{2\kappa\|\theta\|_2^2}.
\]
Replace $\theta$ by $P_H\theta$ and apply
the subgaussian convex-order theorem of Liu and van Handel, using
the proof of Song and Talagrand \cite[Theorem 0.1]{SongTalagrand}. The exponential argument also applies
at a compact nonbinary terminal set, by dropping the nonnegative
remaining-coordinate term.
\end{proof}

The same conclusions hold for limits of the finite-mesh walks used
above. To see this directly, fix positive matrices and the potential
$\Phi$ in the lemma. On the compact cube it has bounded third
derivatives. A centered step of size at most $h$ and covariance
$U\preceq c^{-1}\operatorname{diag}U$ therefore has conditional
potential increase at most $C_\Phi h\,\mathbb E\|\Delta\|^2$.
The total expected squared displacement of a bounded cube martingale
is at most $n$. Thus the accumulated error is at most $C_\Phi hn$,
which tends to zero. Feasible edge completions decrease the potential
without an error: on their segment the Hessian calculation applies to
$U=vv^{\mathsf T}$, so the potential is concave. The same argument
applies to the scalar exponential potential. The finite terminal
simplex has convergent subsequences; a convergent subsequence retains the mean and every comparison,
because each fixed test is continuous on the finite terminal simplex. Equivalently, first use a countable dense set of positive matrix
data at every matrix size and then continuity. These observations also
cover concatenation with the continuous zero-displacement stage.

\begin{theorem}[One repair retains all tests]\label{RRV-thm:common-tests}
Let $P$ be a compact polytope and $R\subset P$ compact. From every
$z\in P$, suppose there is a mean-$z$ law $\mu_z$ on $R$ with a fixed
Gaussian comparison $V-z\preceq_{\rm cx} G_\Sigma$ and
$\mu_z\{A(V-z)\in K\}\ge\alpha>0$, where $K$ is closed, symmetric and
convex. Then each $x\in P$ has a mean-$x$ law $\nu$ on $R$ and
a mean-$z^*$ law $\mu^*$ such that
\[
 \nu\le\alpha^{-1}\mu^*,\qquad
 A(V-z^*)\in K\quad(\nu\hbox{-a.s.}),\qquad
 V-x\preceq_{\rm cx} C\sqrt{\log(2/\alpha)}G_\Sigma.
\]
Put $\tau(\alpha)=\varphi(\Phi^{-1}(\alpha))/\alpha$ for
$0<\alpha<1$ and $\tau(1)=0$. Then
\[
 x-z^*\in\tau(\alpha)\Sigma^{1/2}B_2.
\]
The centered physical support belongs to
\[
 K+\bigl(K\cap\tau(\alpha)(A\Sigma A^*)^{1/2}B_2\bigr).
\]
If $R$ is binary and every $\mu_z$ satisfies
\eqref{RRV-info-eq:matrix}, the same $\nu$ satisfies that inequality with
right side multiplied by $\alpha^{-1}$ and $z$ replaced by $z^*$.
It has
\[
 \HH(\nu)\ge c\sum_i h(x_i)-\log(1/\alpha),\qquad
 c\sum_i I(V_i:Q)\le I(V:Q)+\log(1/\alpha)
\]
for every quantum encoding of $V\sim\nu$.
\end{theorem}
\begin{proof}
Triangulate $P$ with mesh tending to zero, respecting all faces.
At each simplex vertex $z_i$, condition $\mu_{z_i}$ on its good event
and let $t_i$ be the resulting mean. A supporting slack tight at
$z_i$ has nonnegative values and mean zero, so both laws and $t_i$
stay in its minimal face. Affine interpolation of $z_i\mapsto t_i$
is a continuous face-preserving map $T:P\to P$.

Such a map is onto. Apply Brouwer to
$z\mapsto\operatorname{proj}_P(z+x-Tz)$. At a fixed point set
$n=x-Tz$. The projection inequality gives
$\langle n,w-z\rangle\le0$ for every $w\in P$.
Since $Tz$ lies in the minimal face at $z$,
$\langle n,Tz-z\rangle=0$. Taking $w=x$ gives $|n|^2\le0$.
Thus $Tz=x$.

Mix the conditioned and unconditioned laws with the barycentric
coefficients of this $z$ in one simplex. Their limits along a common
subsequence are $\nu,\mu^*$, and the shrinking source simplex tends to
$z^*$. Compactness of $R$ gives the limits. Their means, domination,
closed hard support and every fixed convex or matrix test pass to
the same subsequence. In particular $A(x-z^*)\in K$.

For $W=V-z^*$, a linear test of Gaussian variance
$\sigma^2$ satisfies under $\nu$
\[
 \Pr(|\langle u,W\rangle|>s)
 \le\min\{1,2\alpha^{-1}e^{-s^2/(2\sigma^2)}\}.
\]
Writing $L=\log(2/\alpha)$, integration gives
$\mathbb E_\nu e^{\langle u,W\rangle^2/(10L\sigma^2)}<2$.
For an independent copy $Z'$ of $Z=\langle u,W\rangle$,
symmetrization and expansion of even moments give
$\mathbb E e^{t(Z-\mathbb EZ)}\le e^{80Lt^2\sigma^2}$.
Apply \cite[Theorem 0.1]{SongTalagrand}, on the range of $\Sigma$.
For the mean displacement, domination and convex order give
\[
 \langle u,\mathbb E_\nu W\rangle
 \le\inf_t\{t+\alpha^{-1}\mathbb E(\sigma G-t)_+\}
 =\sigma\tau(\alpha).
\]
Testing $u$ and $-u$ proves the ellipsoid bound. Subtracting
$A(x-z^*)$ from the hard support and using symmetry proves the
displayed refined support.

The atom bound of Lemma~\ref{RRV-info-lem:tests} gives
$\nu(v)\le\alpha^{-1}[\prod_i(z_i^*)^{v_i}(1-z_i^*)^{1-v_i}]^c$.
Taking $-\mathbb E_\nu\log$ yields
\[
 \HH(\nu)\ge c\sum_i\{h(x_i)+
 D(\operatorname{Bern}(x_i)\Vert\operatorname{Bern}(z_i^*))\}
                   -\log(1/\alpha).
\]
Coordinates with $z_i^*\in\{0,1\}$ are fixed by domination.

For completeness, write a classical--quantum state as
$\rho_{VQ}=\sum_v|v\rangle\langle v|\otimes\rho_v$,
$\rho_Q=\sum_v\rho_v$, and
$\rho_{i,s}=\sum_{v:v_i=s}\rho_v$.
In the repaired matrix inequality take
$F_i(s)=\rho_{i,s}/\operatorname{Bern}(z_i^*)(s)$ and
$J=(1-nc)\log\rho_Q$.
Its right side is $\alpha^{-1}\tr\rho_Q=\alpha^{-1}$.
The Gibbs variational principle gives
\[
 D(\rho_{VQ}\Vert\nu\otimes\rho_Q)
 \ge c\sum_iD(\rho_{V_iQ}\Vert
       \operatorname{Bern}(z_i^*)\otimes\rho_Q)-\log(1/\alpha).
\]
Positive regularization handles singular states. If the classical
marginal is $\nu$, the left side is $I(V:Q)$ and each summand is
$I(V_i:Q)+D(\operatorname{Bern}(x_i)\Vert
\operatorname{Bern}(z_i^*))$. Dropping the latter terms proves the
claim. Here $D(\rho\Vert\sigma)=\tr\rho(\log\rho-\log\sigma)$;
the definition includes classical relative entropy on diagonal states.
\end{proof}

\subsection{Proof of Theorem~\ref{RRV-thm:matroid}}\label{RRV-proof:matroid}
First suppose the prescribed point $x$ is dyadic. On the residual
polytope at level $j$, use the construction above with $L=4$,
$\widetilde A_O/\Delta_p$, and rank budget
\[
 r_j=\min\{d,2^jb_T\},\qquad t_T\le r_j\le2^jt_T.
\]
If $d=0$ use the zero-displacement construction only. If a level has
no odd coordinates, it has zero increment. At each spectral failure,
complete that residual face without conditioning and continue to the
next coarser level. Consequently every path remains feasible, has its
conditional mean, and eventually ends at a base.

Let $\mathcal G$ be the event that every inner phase at every level
succeeds. Equations \eqref{RRV-eq:global-budgets} give
\[
 \Pr(\mathcal G^c)\le4\sum_{j\ge1,h\ge0}2^{-h-j-10}
      =1/128.
\]
For $\gamma=1/2-1/p+1/q\in[0,1/2]$, use
\eqref{RRV-eq:dyadic-lift} and \eqref{RRV-eq:binary-profile}.
As $r_j\ge t_T$, the logarithmic factor decreases, and
\[
 \sum_{j\ge1}(j+1)2^{1-j}r_j^\gamma
       \le t_T^\gamma\sum_{j\ge1}(j+1)2^{1-j+j\gamma}
       \le C t_T^\gamma.
\]
This proves \eqref{RRV-eq:matroid-profile} on $\mathcal G$ when
$p$ or the logarithm is the smallest parameter. For the remaining cap,
if $d=t_T\le b_T$ retain the rank cap in every level. If
$b_T=t_T\le d$, every vertex $v\in P_T$ satisfies
\[
 \tfrac12\|v-x\|_1\le\min\{\kappa,R_T\}=b_T.
\]
The diameter gives the first bound. The two Hamming-radius bounds
$\|v-\one_T\|_1,\|x-\one_T\|_1\le R_T$ give the second.
Transport the positive and negative coordinates of $v-x$ within each
component of the face matroid. Their total mass is at most $b_T$,
and every transport direction has physical $\ell_q$ norm at most
$\Delta_q\le\Delta_p$. Thus the physical norm is at most
$b_T\Delta_p\le e^{1/e}\Delta_p t_T^{1-1/p+1/q}$ when $p\ge t_T$.
In this branch the whole feasible edge law is good.

The unselected dyadic path has covariance ratio at most $16$.
Scalar lifting by $2^{1-j}$ preserves that ratio. Every source point
$z\in P_T$ has the same budgets $b_T,d,\Delta_p$ and the same
initial tangent $H$. For a nondyadic source, approximate it by dyadic
convex combinations of the binary vertices of $P_T$. The limits of
the finite terminal laws preserve the mean, the closed good-support
condition and every matrix and Gaussian comparison. Thus, from every
$z\in P_T$, there is an unselected law with the same fixed Gaussian,
matrix coefficient $c=1/16$, and a good event of probability at least
$3/4$, with radius independent of $z$.

Apply Theorem~\ref{RRV-thm:common-tests} once, on this same $P_T$,
with $\alpha=3/4$. This proves every conclusion on one mean-$x$ law.
Its limiting source mean $z^*\in P_T$ is common to all its
matrix-function comparisons. The Gaussian may be written on $H$,
since the whole path lies in $F$. If $t_T=0$, every physical
displacement is zero; no conditioning is needed. Carath\'eodory
reduces the support only when the information comparisons are dropped.
\qed

\begin{proposition}[Sharpness already for disjoint pairs]
\label{RRV-prop:matroid-sharp}
The dimensional order in Theorem~\ref{RRV-thm:matroid} is attained by
partition matroids that choose one element from each of $r$ disjoint
pairs, with $t_T=\kappa=d=r$.
\end{proposition}
\begin{proof}
Use the rank-$r$ lower example in Theorem~\ref{RRV-thm:sharp}.
For its column $a_i$, assign $a_i/2$ and $-a_i/2$ to the two
elements of pair $i$, with marginals $1/2$. Then
$\Delta_p\le1$, $\kappa=d=r$, and every base discrepancy is
$\frac12\sum_i\varepsilon_i a_i$. Take $T=\varnothing$, for which
$R_T=k=r$. The same matrix forces every target norm together.
\end{proof}

\begin{corollary}[Nearest-cell rounding in a submodular base]
\label{RRV-cor:submodular}
Let $f:2^{[n]}\to\mathbb Z$ be submodular with $f(\varnothing)=0$,
and let $x\in B(f)$. There is a mean-$x$ law on integer points of
$B(f)$ whose coordinates lie in
$\{\lfloor x_i\rfloor,\lceil x_i\rceil\}$, with the full conclusions
of Theorem~\ref{RRV-thm:matroid} computed in the translated nearest
cell. Every rank constraint tight at $x$ remains tight.
\end{corollary}
\begin{proof}
Let $a=\lfloor x\rfloor$, $g(S)=f(S)-a(S)$, $y=x-a$ and
$J=\{i:x_i\notin\mathbb Z\}$.
The nearest cell is
$\{0\le z\le\mathbf1_J:z(S)\le g(S),\ z([n])=g([n])\}$.
Because it is nonempty and $z\ge0$, every $g(S)\ge0$.
Define
\[
 g_0(S)=\min_{U\supset S}g(U),\qquad
 r(S)=\min_{U\subset S}\{g_0(U)+|(S\setminus U)\cap J|\}.
\]
Both functions are integer-valued, normalized, nondecreasing and
submodular. For $g_0$, take minimizing supersets and use their union
and intersection. For $r$, use minimizing subsets and the same
union--intersection inequality; the cardinality terms add identically.
Also $r(\{i\})\le1$, so the rank axioms identify $r$ as a matroid
rank function. For nonnegative $z$, the inequalities $z(S)\le g(S)$
are equivalent to $z(S)\le g_0(S)$. Adding $z_i\le\mathbf1_J(i)$ makes them
equivalent to $z(S)\le r(S)$, by the definition of $r$ and the reverse
choice $U=S$. Finally $r([n])\le g([n])$, while the feasible point
$y$ has total $g([n])$, so equality holds. The translated nearest
cell is therefore $B(r)$. Apply Theorem~\ref{RRV-thm:matroid} and
translate back. The supporting slack argument retains every tight
constraint.
\end{proof}

\begin{corollary}[Independent sets and integral polymatroids]
\label{RRV-cor:independence}
Let $x$ belong to the independence polytope $P(M)$ of any matroid,
let $F$ be its minimal face, and suppose $\|a_i\|_p\le1$ for a
fixed $2\le p\le\infty$. Put
\[
 H=\operatorname{span}(F-F),\qquad
 t=\min\{\operatorname{rank}(A|_H),r_M(E)\}.
\]
One law on independent-set indicators has mean $x$, stays in $F$,
and satisfies
\[
 |X|\in\{\lfloor x(E)\rfloor,\lceil x(E)\rceil\},\qquad
 \|A(X-x)\|_q\le C\sqrt{\min\{p,\log(2m/t),t\}}\,
                          t^{1/2-1/p+1/q}\quad(q\ge p)
\]
at every outcome, with zero physical error when $t=0$.
It also has all the coefficient Gaussian, entropy, matrix-function
and quantum-information conclusions of Theorem~\ref{RRV-thm:matroid}.
The dimensional profile is sharp already on faces consisting of bases.

If $f$ is any normalized, nondecreasing integer-valued submodular
function and $x\in P(f)$, the same conclusion holds in its nearest
integer cell, translated to a matroid independence polytope. All
parameters are computed on that cell, and each coordinate is a floor
or ceiling of $x_i$.
\end{corollary}
\begin{proof}
Write $r=r_M(E)$. Adjoin $r$ free dummy elements and truncate
$M\oplus U_{r,r}$ to rank $r$. Give every dummy feature zero.
The point $x$ extends to a base point $\widetilde x$ by choosing
dummy marginals with total $r-x(E)$: take $\lfloor r-x(E)\rfloor$
ones, at most one fractional coordinate, and zeros elsewhere.
Indeed the original coordinates satisfy the independence inequalities,
the dummy coordinates satisfy their unit bounds, and the total is $r$.
The rank inequalities of the truncation are
$z(S)\le\min\{r_{M\oplus U_{r,r}}(S),r\}$, so this is a base point.

In the minimal face at $\widetilde x$, every integral dummy stays
fixed. The remaining dummy, when present, equals a constant minus the
cardinality of the original independent set. Thus projection to the
original coordinates is one-to-one on the vertices of this face and
forces the displayed nearest-integer cardinality.
The projection of its tangent lies in $H$: every slack exposing $F$
is still a nonnegative slack in the extension and vanishes at
$\widetilde x$. Its physical rank is at most
$\operatorname{rank}(A|_H)$, its basis diameter is at most $r$, and
its exchange norms are at most two. Theorem~\ref{RRV-thm:matroid}
applies. To replace its possibly smaller effective rank $u$ by $t$,
write $\eta=1/2-1/p+1/q$.
The function $s^\eta\sqrt{\min\{p,\log(2m/s),s\}}$ increases up
to a universal factor. The $p$ and $s$ branches increase. On the
logarithmic branch, $p\le4$ gives a ratio at most
$\sqrt{4/\log2}$; if $p>4$, then $\eta\ge1/4$, and for
$v=\log(t/u)$ the ratio is at most
$e^{-v/4}\sqrt{1+v/\log2}$, which is universally bounded.
This proves the hard profile.

The coordinate projection is a contraction and maps the lifted
tangent into $H$. Its Gaussian covariance is therefore at most $P_H$;
adding an independent Gaussian with the remaining covariance gives the stated coefficient
comparison. The bijection of vertices gives
$\mathsf H(\widetilde X)=\mathsf H(X)$ and
$I(\widetilde X:Q)=I(X:Q)$ for every encoding of $X$.
Dropping the nonnegative dummy terms in the entropy and information
bounds preserves their asserted constants. Taking dummy matrix tests
equal to the identity gives the same source-relative matrix comparison.

For the final assertion, let $a=\lfloor x\rfloor$ and use the
functions $g,g_0,r$ from the preceding proof. Without imposing the
full-total equation, that calculation identifies the translated nearest
cell with $P(r)$. Apply the independent-set result there and translate
back. Supporting slacks retain the original tight constraints.
\end{proof}

\section{The spectral state and its covariance}
\label{RRV-sec:spectral-state}
This section proves Lemma~\ref{RRV-lem:spectral-covariance}.
The weighted spectral potential comes from
Guo--Fang--Lu \cite[Sections 2--4]{GFLspectral}. We keep its
row cleanup and add feasible-face equations and stopped observations.
Within this section, $A=(a_{ij})$ denotes the heavy matrix after
normalization to unit Euclidean columns. Let $z^0$ be the initial point
of its sign polytope,
$K=16L$ and $\eta=1/(KN)$.
\subsection{Retained row entries and the spectral potential}

We use the row state of \cite[Sections~2--3]{GFLspectral}, with row
sums centered at $Az^0$. For each row $i$, a set $T_i\subset V$
records its retained entries. Put
\[
 d_i=c_i+\sum_{j\in T_i}a_{ij}z_j,\qquad
 q_i=\sum_{j\in T_i}a_{ij}^2.
\]
Let $V$ be the active coordinates. Initially retain all nonzero entries, take
$c_i=-\sum_j a_{ij}z^0_j$, and perform the cleanup described below.
Thus every initial tracked sum is $d_i=0$.
Whenever an entry is removed, replace
$c_i$ by $c_i+a_{ij}z_j$, so its removal leaves $d_i$ unchanged.

Cleanup removes every entry of a coordinate that has reached
$\{-1,1\}$. It then repeatedly removes an entry with
$a_{ij}^2>q_i/K$, updating $q_i$ after each removal, until
\begin{equation}\label{RRV-state-eq:spreading}
 a_{ij}^2\le q_i/K\qquad(j\in T_i).
\end{equation}
Tie-breaking may be fixed in advance. A row is large when $q_i>K^2$,
medium when $0<q_i\le K^2$, and completed when $q_i=0$.
For each medium row keep a nonincreasing scale $r_i$ with
\begin{equation}\label{RRV-state-eq:scales}
 q_i\le r_i^2<4q_i,\qquad r_i\le K.
\end{equation}
One explicit rule is to start from
$a_i^*=\max_{j\in T_i}|a_{ij}|$, double until reaching the least
$2^k a_i^*$ whose square is at least $q_i$, and use the minimum of
this candidate, $K$, and the previous scale if one exists.

For a medium row define the remaining coordinate energy and its
two safety functions by
\begin{align}
 G_i(z)&=\sum_{j\in T_i}a_{ij}^2(1-z_j^2),\label{RRV-state-eq:energy}\\
 u_{i\sigma}(z)&=\frac{\sigma d_i-2K^3}{r_i}
                    +\frac{G_i(z)}{2r_i^2}+12K,
                    \qquad\sigma\in\{-1,1\}.\label{RRV-state-eq:barrier}
\end{align}
We keep $d_i=0$ for large rows and $u_{i\sigma}\le0$ for medium
rows. For a large row an update direction $h$ must be orthogonal
to its retained row vector. For a medium pair with
$u_{i\sigma}\ge-1$, it must be orthogonal to $\nabla u_{i\sigma}$.

On the active coordinates let $b_i$ be the retained row vector,
and let $p_i=b_i\circ b_i$. Define
\begin{align}
 w_{i\sigma}&=\frac{K^2}{2r_i^4}e^{u_{i\sigma}/(2K)},
 &W&=\sum_{i\ \mathrm{medium},\,\sigma=\pm1}
                            w_{i\sigma}p_ip_i^{\mathsf T},\label{RRV-state-eq:W}\\
 B&=\frac1K\sum_{i\ \mathrm{large}}\operatorname{diag}(p_i),
 &M&=W+B+\eta\mathbf1\mathbf1^{\mathsf T}.\label{RRV-state-eq:M}
\end{align}
Write $\lambda=\lambda_{\max}(M)$ and
\begin{equation}\label{RRV-state-eq:potential}
 \Phi=(\lambda-1)_+^3-\eta\|z\|_2^2.
\end{equation}
The norm in this expression includes all coordinates, including
those already fixed. When differentiating within one update, all
retained sets, offsets and scales are kept fixed.

\begin{lemma}[Removal and cleanup]
\label{RRV-state-lem:cleanup}
For every $K\ge16$, the preceding rules have the following properties.
The total absolute value of entries removed by the dominance rule
from any row is at most $2K$, and throughout the walk,
\begin{equation}\label{RRV-state-eq:tracking}
 |(A(z-z^0))_i-d_i|\le4K.
\end{equation}
Initially $\lambda\le2/K<1$ and $\Phi=-\eta\|z^0\|_2^2\le0$.
Cleanup preserves the large-row identities and the medium-row
inequalities, and cannot increase $\lambda$ or $\Phi$.
\end{lemma}
\begin{proof}
These are \cite[Lemmas~3.1--3.2 and Appendix~A]{GFLspectral}; the
following details also check their dependence on $K$ and the
arbitrary initial point.
At the first dominant removal in a row, its retained mass $Q$
satisfies $Q<K$ because the removed entry has absolute value at
most one. At every such removal of $a$,
\[
 \sqrt Q-\sqrt{Q-a^2}
   =\frac{a^2}{\sqrt Q+\sqrt{Q-a^2}}
   >\frac{|a|}{2\sqrt K}.
\]
Other removals only decrease $Q$, so telescoping gives a total
absolute value below $2K$. An entry removed at a fixed coordinate
causes no later error; an entry removed by dominance causes error
$a_{ij}(z_j-z_j^{\rm removal})$ of absolute value at most
$2|a_{ij}|$. This proves \eqref{RRV-state-eq:tracking}, including the
offset $-Az^0$.

For scale validity, the candidate before taking minima belongs to
$[\sqrt{q_i},2\sqrt{q_i})$, while the old scale and $K$ are at
least $\sqrt{q_i}$. Every scale therefore satisfies
\eqref{RRV-state-eq:scales} and can only decrease.

A newly medium row has $d_i=0$. Writing $t=K/r_i\ge1$ and
using $0\le G_i\le q_i\le r_i^2$ gives
\[
 \log(2r_i^2w_{i\sigma})
 \le2\log t-Kt+6+\frac1{4K}
 \le-\frac K2<-\log K.
\]
The middle expression decreases for $t\ge1$, and the last
inequalities hold for every $K\ge16$. Thus
$2r_i^2w_{i\sigma}\le1/K$.
Weighted Cauchy--Schwarz gives
$p_ip_i^{\mathsf T}\preceq q_i\operatorname{diag}(p_i)$;
hence the sum of the two new medium terms is bounded by
$\operatorname{diag}(p_i)/K$. This is covered by the diagonal
term previously assigned to a large row. Also,
$u_{i\sigma}\le-2K^2+12K+1/2<-1$ at its entry to the medium class.
Initially every row has $d_i=0$, so the same calculation and
$\sum_i a_{ij}^2\le1$ give $W+B\preceq I/K$ and
$\lambda\le1/K+\eta s\le2/K$.

For an existing medium row, removal decreases $G_i$ and preserves
$d_i$. At fixed scale its safety function and weight can only
decrease. During a subsequent scale decrease,
\[
 \frac{\partial u}{\partial r}
 =\frac{12K-u-G/(2r^2)}r,\qquad
 \frac{\partial\log w}{\partial r}
 =\frac{2-(u+G/(2r^2))/(2K)}r.
\]
Both derivatives are positive while $u\le0$ and $G\le r^2$,
which holds throughout the scale change. Thus neither $u$ nor
$w$ increases. The vector $p_i$ decreases entrywise. Existing
medium terms therefore decrease entrywise; all matrices involved
are entrywise nonnegative, so their largest eigenvalue cannot
increase. A coordinate fixation restricts $M$ to a principal
submatrix. Large-row diagonal reductions and their replacements
by medium-row terms decrease it in positive semidefinite order.
Completed rows contribute nothing. These observations establish
all cleanup assertions. The full vector $z$ is unchanged during
cleanup, so the quadratic part of $\Phi$ is unchanged as well.
\end{proof}

\subsection{The dimension margin and the covariance}
The face tangent has dimension at least $s/L=16s/K$.
Since $\sum_i q_i\le s$, fewer than $s/K^2$ rows are large.
A nearly tight pair contributes more than
$K^2e^{-1/(2K)}/32$ to $\one^{\mathsf T}W\one$, so, when
$\lambda\le2$, there are fewer than $5s/K$ row constraints in total.
The spreading condition gives
\[
 \tr W\le\lambda s/K,\qquad
 \tr M\le(\lambda+1)s/K+\eta s.
\]
Let $E$ be the span of eigenvectors of $M$ with eigenvalues at least
$\lambda/2$. Then $\dim E\le4s/K+2/K$.
The top eigenvalue has gap at least $\eta$: if $N_0=W+B$, a
nonnegative top eigenvector has scalar product at least one with
$\one$, giving $\lambda_1(M)\ge\lambda_1(N_0)+\eta$, while
min--max on $\one^\perp$ gives $\lambda_2(M)\le\lambda_1(N_0)$.
Let $v$ be the positive unit top eigenvector.

For $\lambda>1$, intersect the feasible tangent with the row equations,
$\nabla\Phi^\perp$, and $P_EW'[h]v=0$. Impose also the $a$ stopped
observations. The resulting subspace $H_0$ has
\[
 \dim H_0>7s/K-1-2/K-a
       \ge13s/(2K)-1-2/K>6s/K\qquad(s>4K).
\]
The spectral condition makes $\lambda'[h]=0$, and eigenvalue
differentiation gives
\[
 \lambda''[h,h]\le v^{\mathsf T}W''[h,h]v
                       +(4/\lambda)\|W'[h]v\|_2^2.
\]
Put $\beta_0=1/(2K)$ and
$g_{i\sigma}=\sigma b_i/r_i-(p_i\circ z)/r_i^2$.
Since $|(b_i)_j|/r_i\le K^{-1/2}\le1/4$,
$(g_{i\sigma})_j^2\le2(p_i)_j/r_i^2$ and $\|g_{i\sigma}\|_2\le2$.
Define
\[
 S=\sum_{i,\sigma}w_{i\sigma}\beta_0^2(p_i^{\mathsf T}v)^2
                         g_{i\sigma}g_{i\sigma}^{\mathsf T},\qquad
 D=\sum_{i,\sigma}\frac{w_{i\sigma}\beta_0}{r_i^2}
                  (p_i^{\mathsf T}v)^2\operatorname{diag}(p_i).
\]
Then $S_{jj}\le D_{jj}/K$ and
$v^{\mathsf T}W''[h,h]v=h^{\mathsf T}(S-D)h$.
Writing $W=CC^{\mathsf T}$ with columns
$\sqrt{w_{i\sigma}}p_i$, one has $W'[h]v=C\zeta$ with
$\|\zeta\|^2=h^{\mathsf T}Sh$. Therefore
\begin{equation}\label{RRV-eq:state-curvature}
 \lambda''[h,h]\le h^{\mathsf T}(5S-D)h\qquad(h\in H_0).
\end{equation}

The Bansal--Garg covariance theorem \cite[Theorem 2.5]{Bansal}
says that a subspace of dimension at least $(1/\kappa+\zeta)s$
admits $U_0\succeq0$ with range in it, diagonal at most one,
$U_0\preceq\kappa\operatorname{diag}U_0$ and $\tr U_0\ge\zeta s$.
Take $\kappa=K/5$, $\zeta=1/K$ and $U=U_0/\kappa$.
Then $\|U\|\le1$, $\tr U\ge5s/K^2$, and
\[
 \tr((5S-D)U)
 \le K\sum_jS_{jj}U_{jj}-\sum_jD_{jj}U_{jj}\le0.
\]
Together with \eqref{RRV-eq:state-curvature}, $\lambda'=0$ and
$\nabla\Phi\perp\operatorname{range}U$, the chain rule proves
\eqref{RRV-eq:spectral-covariance}. For $\lambda\le1$,
$\nabla^2\Phi=-2\eta I$; the larger tangent after the row equations,
additional observations and $\nabla\Phi^\perp$ gives the same
covariance directly.

\subsection{Uniform small steps and the terminal heavy bound}
For the fixed input, the active sets, retained sets and positive scales
have finitely many possibilities. The offsets stay in compact intervals
$|c_i|\le2N$. With such data fixed, the entries of $M$ and their
first three derivatives are bounded on a compact parameter set.
The top eigenvalue has gap at least $\eta$, so its first three
derivatives are bounded there as well. The scalar function
$(t-1)_+^3$ has locally Lipschitz second derivative. Thus, uniformly
in all cleaned states and unit directions,
\[
 |\Phi(z+h)-\Phi(z)-\langle\nabla\Phi,h\rangle
       -\tfrac12h^{\mathsf T}\nabla^2\Phi h|\le C\|h\|^3.
\]
This proves the Taylor estimate used in
\eqref{RRV-eq:potential-failure}. A nearly tight safety function
has its gradient annihilated and its Hessian negative semidefinite,
so it stays nonpositive along sufficiently short allowed segments.
Every other pair starts below $-1$ and has gradient norm at most two;
a uniform step shorter than $1/4$ retains its safety.

Throughout a successful path, $\Phi\le1/4$ and $\eta\|z\|^2\le1/K$,
so $(\lambda-1)_+^3<1$ and $\lambda<2$ as required.
When at most $8K$ coordinates remain, there are no large rows:
$q_i\le8K<K^2$. Medium safety gives $|d_i|\le2K^3$, and
\eqref{RRV-state-eq:tracking} adds at most $4K$.
Completing the last $8K$ coordinates changes each row by at most
$16K$. This proves the last assertion of
Lemma~\ref{RRV-lem:spectral-covariance}.

\section{Sampling the sharp constrained law}
\begin{question}\label{RRV-question:all-matroids}
Can a randomized polynomial-time algorithm, using an independence
oracle for the matroid and rational input features and marginals,
sample a law satisfying Theorem~\ref{RRV-thm:matroid}, with the
same asymptotic hard profile and coefficient Gaussian, while keeping
all inclusion probabilities prescribed?
\end{question}
The proof reduces the geometry to binary residual polytopes with edge
length four. Its remaining computational burdens are the spectral mesh
and the final mean repair. A sampler must control both without losing
the common-law conclusion or its marginal localization.


\begin{thebibliography}{99}
\bibitem{RR} V.~Reis and T.~Rothvoss,
\emph{Vector balancing in Lebesgue spaces},
Random Structures Algorithms \textbf{62} (2023), 667--688.
\href{https://doi.org/10.1002/rsa.21113}{doi:10.1002/rsa.21113};
\arxiv{2007.05634v2}.

\bibitem{Ercan} E.~Ercan,
\emph{Vector balancing in convex order}, 28 September 2026,
\arxiv{2609.38228v1}.
Theorem~2.1, Corollary~2.3, Theorem~3.16, Corollary~3.17,
and Section~20.

\bibitem{Prekopa} A.~Pr\'ekopa,
\emph{On logarithmic concave measures and functions},
Acta Sci. Math. (Szeged) \textbf{34} (1973), 335--343.
\href{https://acta.bibl.u-szeged.hu/14411/1/math_034_335-343.pdf}{Author's paper}.

\bibitem{Sion} M.~Sion, \emph{On general minimax theorems},
Pacific J. Math. \textbf{8} (1958), 171--176.
\href{https://doi.org/10.2140/pjm.1958.8.171}{doi:10.2140/pjm.1958.8.171}.

\bibitem{GFL} S.~Guo, E.~X. Fang and J.~Lu,
\emph{Vector balancing via directional total variation},
2026, \arxiv{2609.11189v1}.

\bibitem{KL} S.~R. Karingula and S.~Lovett,
\emph{An elementary proof of the Koml\'os conjecture},
2026, \arxiv{2609.20979v2}.

\bibitem{EdmondsUnion}J.~Edmonds, \emph{Matroid partition}, in \emph{Mathematics of the
Decision Sciences, Part I}, Lectures in Applied Mathematics
\textbf{11}, American Mathematical Society, 1968, 335--345.
Reprinted with the author's introduction in \emph{50 Years of Integer
Programming 1958--2008}, 2010, 199--217.
\url{https://doi.org/10.1007/978-3-540-68279-0_7}.


\bibitem{GFLspectral}S.~Guo, E.~X. Fang and J.~Lu,
\emph{Vector balancing in polynomial time}, 2026,
\arxiv{2609.23540v2}. Sections 2--4.
\bibitem{Bansal}N.~Bansal, \emph{On a generalization of iterated and
randomized rounding}, Theory of Computing \textbf{20} (2024), no.~6,
1--23, Theorem 2.5. \url{https://doi.org/10.4086/toc.2024.v020a006}.
\bibitem{Freedman}J.~A. Tropp, \emph{Freedman's inequality for matrix
martingales}, Electron. Commun. Probab. \textbf{16} (2011), 262--270,
Theorem 1.1 in scalar dimension. \arxiv{1101.3039v1}.
\bibitem{SongTalagrand}A.~Song and M.~Talagrand,
\emph{A very short proof of the subgaussian convex-order comparison
theorem}, 2026, \arxiv{2610.07876v1}, Theorem 0.1.
\bibitem{Lieb}E.~H. Lieb, \emph{Convex trace functions and the
Wigner--Yanase--Dyson conjecture}, Adv. Math. \textbf{11} (1973),
267--288. \url{https://doi.org/10.1016/0001-8708(73)90011-X}.
\end{thebibliography}
\end{document}